\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\hypersetup{pdftitle={Projective planes, partite links and generalized daisies},pdfauthor={Matthew Teschke}}
\title{Projective planes, partite links and generalized daisies}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
How dense can a $3$-graph be if every vertex link is $K_{t+1}$-free?
For $t\ge32$ we prove that the maximum limiting density is at most
$\rho_*=(t-1)^2/(t^2-t+2)$, with equality if and only if a projective
plane of order $q=t-1$ exists. The same equivalence holds for
F\"uredi's problem with $t$-partite links. This proves Goldwasser's
conjecture for every prime power $q\ge31$. The converse recovers
the points of the plane from clusters of vertices and its lines
from missing triples.

The same threshold cannot be attained in higher uniformity.
For $r\ge4$ and $t\ge32$, the Tur\'an density of the generalized
daisy $D_{r,t+1}$ falls short of $\rho_*$ by at least
$10^{-10}t^{-3}$. Along prime powers $q$ the gap has order $t^{-3}$
uniformly in $r$.

For $D_{r,t+1}$ with $r\ge3$, Haiwen Luo proved the positive
codegree bound \mbox{$(q-1)q^{r-1}/(q^r-1)$} for all $q\ge2$,
with equality for prime powers. In uniformity three we show that for
each $q\ge2$ equality holds if and only if a plane of order $q$
exists. In particular, the Bruck--Ryser theorem excludes equality
at order six. The finite $3$-graphs attaining
Luo's bound are precisely the balanced independent blow-ups of the
noncollinear triples of such planes. For positive codegree we prove an optimal linear bound
on the edit distance in terms of the deficit. For ordinary density
we prove stability in edit distance to the recursive construction
when $t\ge32$.
\end{abstract}

\section{Introduction}\label{sec:intro}

In a projective plane, the lines through a point partition
the remaining points. Take the noncollinear triples as edges of a
$3$-graph. In the link of any point, two other points are adjacent
exactly when they lie in different parts of this partition. Can
one recover the plane just from a restriction on the links and
the density of the triples?

F\"uredi asked how dense a $3$-uniform hypergraph can be if the
link of each vertex can be colored with $t$ colors. He posed the
question at Oberwolfach in 2004 \cite[Problem~14, p.~5]{MPS},
extending the bipartite link conjecture of Erd\H{o}s and S\'os
\cite[p.~328]{FF}. A weaker restriction forbids a clique of order
$t+1$ in each link. Tur\'an's theorem gives the same upper bound
in both problems if we consider the links separately. The difficulty
is that each triple must have the same status in all three links.

For $t\ge32$ we show that Goldwasser's proposed density
\mbox{$\rho_*=(t-1)^2/(t^2-t+2)$} is attained in either problem
if and only if a plane of order $t-1$ exists. Goldwasser replaces
each point by a class and recurses inside each class. We reverse
this process. Near equality, pairs with many missing completions
reveal an approximate partition into point classes. Missing triples
on suitable representatives then determine the lines.

\subsection{Definitions}

Fix integers $r\ge3$ and $t\ge2$ and put $a=1/t$. An $r$-graph
$\mathcal H$ is a family of $r$-subsets of $V$, with
$e(\mathcal H)$ edges. The link $L(S)$ of $S\subseteq V$ consists
of the sets $e\setminus S$ for edges $e\supseteq S$. We write
$L(x)$ for a vertex link.

Following the terminology of Bollob\'as, Leader and Malvenuto \cite{BLM},
we consider the generalized daisy $D_{r,t+1}$. It has a core of size
$r-2$ and $t+1$ further vertices. Its edges are the unions of the core
with all pairs of further vertices. A copy need not be induced.
Thus an $r$-graph is daisy-free precisely when each $(r-2)$-link
is $K_{t+1}$-free.

Write $\pi(F)$ for the limiting maximum of $e(\mathcal H)/\binom nr$
over $F$-free $r$-graphs on $n$ vertices. Set $\pi_r=\pi(D_{r,t+1})$.
Write $\pi_{\mathrm{link}}(t)$ for the analogous limit over $3$-graphs
whose vertex links each admit a proper coloring with at most $t$ colors.
Tur\'an's theorem \cite{Turan} applied to the links gives
$\pi_{\mathrm{link}}(t)\le\pi_3\le1-1/t$.
Hou, Hou, Liu, Zeng and Zhang
\cite[Theorems~1.2 and~1.3, pp.~2--3]{HHLZZ} bounded both
$\pi_{\mathrm{link}}(t)$ and $\pi_r$ by $1-1/t-1/(12t^2)$ for $t\ge2$.

For positive codegree we ask how many completions we can
guarantee for every set that has at least one. For a nonempty
$r$-graph let
$\delta^+_{r-1}$ be the minimum number of completions of an
$(r-1)$-set among sets having at least one completion.
Write $\gamma^+_{r-1}(F)$ for the limiting maximum of $\delta^+_{r-1}/n$
over nonempty $F$-free $r$-graphs. Pikhurko \cite{Pik} established the
general limit theorem for positive degrees. We give short proofs of
all limits needed here in Section~\ref{sec:prelim}.

For $t\ge3$ put $q=t-1$, $s=q^2+q+1$ and $k=1-a+a^2$.
A plane of order $q$ has $s$ points. In an equal partition indexed
by these points, $h_*=a^2/k=1/s$ is the fraction of vertices in one
class and $u_*=1-h_*=(1-a)/k$ the fraction outside it. The two
densities we shall encounter are
\[
 c_*=(1-a)u_*=\frac{q^2}{s},\qquad
 \rho_*=\frac{(1-a)^2}{1-a+2a^2}=\frac{q^2}{s+1}.
\]

Here $c_*$ is the normalized positive codegree when the classes are
independent, and $\rho_*$ is the limiting edge density when we
recurse inside them.

\subsection{Exact density, separation and equality}

The star $F^3_{1,t+1}$ in the AIM problem collection is $D_{3,t+1}$.
Goldwasser conjectured that a recursive construction from a projective
plane gives the exact density whenever the plane exists
\cite[\S3, item~12, p.~11]{MPS}.

\begin{theorem}[Exact density in uniformity three]\label{thm:plane}
For every $t\ge32$,
\[
 \pi_{\mathrm{link}}(t)\le\pi(D_{3,t+1})\le
 \rho_*=\frac{(t-1)^2}{t^2-t+2}.
\]
Both inequalities are equalities whenever a projective plane of order
$q=t-1$ exists, in particular for every prime power $q\ge31$.
\end{theorem}

Passing to a vertex link reduces the uniformity by one. This
gives the same upper bound in higher uniformities, but already
in uniformity four the vertex links impose conflicting requirements
on a single edge.

\begin{theorem}[Separation in higher uniformities]\label{thm:separation}
For every $t\ge32$ and $r\ge4$,
\[
 \rho_*-\pi(D_{r,t+1})\ge 10^{-10}t^{-3}.
\]
If $q=t-1$ is a prime power, then
\[
 10^{-10}t^{-3}\le \pi_3-\pi_r=\rho_*-\pi_r<3q^{-3}.
\]
Thus the gap is $\Theta(t^{-3})$ uniformly in $r\ge4$ as $q$ tends
to infinity through prime powers.
\end{theorem}

The lower bound on $\rho_*-\pi_r$ requires no plane. The upper bound on the gap
uses the finite-field construction of Ellis, Ivan and Leader
\cite[proof of Theorem~5]{EIL}. For example,
$\pi_{\mathrm{link}}(32)=\pi_3=961/994$ and
$\pi_4\le961/994-10^{-10}/32^3$.

For positive codegree the natural construction stops after the
first partition. Pairs within a class then have no completions
and do not enter the minimum. Haiwen Luo \cite[Theorem~2]{Luo} proved that for every $q=t-1\ge2$
and $r\ge3$,
\[
 \gamma^+_{r-1}(D_{r,t+1})\le U(r,q):=\frac{(q-1)q^{r-1}}{q^r-1}.
\]
Luo's Main Theorem \cite{Luo} gives equality in every uniformity
when $q$ is a prime power. His clique parameter is our $t+1$.
In uniformity three, $U(3,q)=q^2/s=c_*$. We characterize the
orders for which this bound is attained.

\begin{theorem}[Equality and projective planes]\label{thm:plane-converse}
For every integer $t\ge3$,
\[
 \gamma^+_2(D_{3,t+1})=c_*
 \quad\Longleftrightarrow\quad
 \text{there exists a projective plane of order }q=t-1.
\]
In particular, $\gamma^+_2(D_{3,8})<36/43$.
For $t\ge32$ these conditions are also equivalent to each of
$\pi_3=\rho_*$ and $\pi_{\mathrm{link}}(t)=\rho_*$.
\end{theorem}

The converse turns obstructions to projective planes into strict
density bounds. For ordinary density, consider $q\equiv33\pmod{36}$. Then
$q\equiv1\pmod4$ and $3\mid q$ while $9\nmid q$. A sum of two
squares divisible by three has both summands divisible by nine,
as one sees modulo three. Thus $q$ cannot be a sum of two squares,
and Bruck--Ryser \cite{BR} rules out a plane. In particular,
\[
 \pi_{\mathrm{link}}(34)\le\pi(D_{3,35})<1089/1124.
\]

For positive codegree the converse reaches smaller orders. At
$t=7$ the strict inequality follows from the nonexistence of a
plane of order six \cite{BR}. It answers part of Luo's Question~1
\cite{Luo} by excluding his upper endpoint in the first case
where $q$ is not a prime power. The argument does not determine
the exact value.

In the finite positive codegree problem we can also recover every
edge of an extremal example.

\begin{corollary}[Finite equality in positive codegree]\label{cor:finite}
Let $t\ge3$. Every nonempty finite $D_{3,t+1}$-free $3$-graph
on $n$ vertices with $\delta^+_2/n\ge c_*$ is a balanced independent
blow-up of the noncollinear triples of a projective plane of order $q$.
In particular, $s\mid n$ and $\delta^+_2/n=c_*$.
\end{corollary}

Near equality we allow rounding. Call a partition \emph{equitable}
if its class sizes differ by at most one. In an \emph{equitable
recursive construction} we proceed as follows. At every node
containing at least $s$ vertices,
partition its vertices equitably into $s$ classes indexed by the
points of a projective plane of order $q$. Include all triples from three noncollinear classes and no triples
meeting exactly two classes or three collinear classes.
Recurse independently inside every class, allowing the plane to vary
from node to node. A node containing fewer than $s$ vertices is
terminal and induces an empty $3$-graph.

\newpage
\begin{corollary}[Stability in edit distance]\label{cor:edit}
Fix $t\ge3$ and suppose a projective plane of order $q=t-1$ exists.
Let $\mathcal H_n$ be $D_{3,t+1}$-free $3$-graphs on $n$ vertices.
\begin{itemize}
\item If $\mathcal H_n$ is nonempty for all sufficiently large $n$
and $\delta^+_2(\mathcal H_n)/n\to c_*$, then $\mathcal H_n$ can
be made into an equitable independent blow-up of the noncollinear
triples of a plane of order $q$ by adding or deleting $o(n^3)$ edges.
\item If $t\ge32$ and $e(\mathcal H_n)/\binom n3\to\rho_*$, then
$\mathcal H_n$ can be made into an equitable recursive construction
by adding or deleting $o(n^3)$ edges.
\end{itemize}
\end{corollary}

For $q=2$ the independent construction is the balanced blow-up of
the complement of the Fano plane. The first assertion gives an
edit-distance version of its asymptotic uniqueness, discussed by
Balogh, Halfpap, Lidick\'y and Palmer
\cite[Theorem~2.4 and Section~5]{BHLP}. In fact, for positive
codegree we can bound the fraction of triples that need editing
linearly in the deficit.

\begin{corollary}[Linear stability for positive codegree]\label{cor:linear}
Fix $t\ge3$ for which there is a projective plane of order $q=t-1$.
For a nonempty $D_{3,t+1}$-free $3$-graph $\mathcal H$ on $n\ge s$
vertices put $\varepsilon=c_*-\delta^+_2(\mathcal H)/n$.
Let $d_{\mathrm{edit}}$ be the minimum number of edge additions and
deletions needed to obtain an equitable independent blow-up of the
noncollinear triples of a plane of order $q$. There is a constant
$C_t$ such that
\[
 d_{\mathrm{edit}}\le C_t\varepsilon n^3.
\]
The linear dependence on $\varepsilon$ is optimal even without isolates.
\end{corollary}

\subsection{Intermediate values of the link parameter}

Below the threshold of Theorem~\ref{thm:plane}, a useful comparison
for ordinary density comes from positive codegree. Luo's argument
also yields $\pi_r\le U(r,q)$. Write $d(F)$
for the number of completions of an $(r-1)$-set in a daisy-free
$r$-graph with $e$ edges on $n$ vertices. With unit vertex weights,
Luo's Lemma~1 \cite{Luo} bounds the sum of his link pairing
quantities by $ne$. For each covered $F$, restrict the $r-1$ links
of $F\setminus\{v\}$, $v\in F$, to the completions of $F$.
Each is $K_{q+1}$-free, since such a clique would extend by $v$.
Luo's Theorem~3 \cite{Luo} thus gives a lower bound of
$b_{r-1}(q)d(F)^2=d(F)^2/(rU(r,q))$ for the summand at $F$.
Since $\sum_F d(F)=re$, Cauchy--Schwarz on \emph{all}
$\binom n{r-1}$ sets, including those with no completion, gives
\[
 \frac{(re)^2}{\binom n{r-1}}\le\sum_F d(F)^2\le rU(r,q)\,ne.
\]
Thus $e/\binom nr\le nU(r,q)/(n-r+1)$, giving the claim in the limit.

The following estimates apply for every $t\ge3$. Their main use here
is in the range $3\le t\le31$, below the threshold of
Theorem~\ref{thm:plane}. Put
\[
\begin{aligned}
 X_t&=\frac t2+\frac{13}2-\frac1t+\frac1{2t^2}+\frac4{t-1},\\
 Y_t&=\frac{6t-9}8+\left(1-\frac1t\right)\left(4-\frac1{2t}\right)
     -\frac4{(t-1)^2}.
\end{aligned}
\]
\begin{theorem}[Intermediate density bounds]\label{thm:all}
For $t\ge3$ and $r\ge3$, the quadratic and rational bounds
\eqref{eq:root} and \eqref{eq:rational} hold. Explicitly,
\[
 \pi_r\le 1-\frac1t-\frac{2}{t(X_t+\sqrt{X_t^2+4Y_t})}
 <1-\frac1t-\frac{2}{t(t+17)}.
\]
The quadratic bound first improves on $U(r,q)$ at $t=16$ for $r=3$
and at $t=18$ for every $r\ge4$.
\end{theorem}

Both bounds improve on the deficit $1/(12t^2)$ of Hou et al.~\cite{HHLZZ}. For small $t$ stronger estimates
are available. The flag-algebra bounds for $\pi_3$ reported by
Balogh, Clemen and Lidick\'y \cite[Tables~1--2]{BCL} are $0.50409$
for $J_4=D_{3,4}$ and $0.64475$ for $J_5=D_{3,5}$.
Table~\ref{tab:bounds} compares the bounds.

\subsection{Organization of the paper}

Section~\ref{sec:prelim} sets up ordered sampling and a greedy
partition of each clique-free link. If $y,z$ share a part in the
link of $x$, the triple $xyz$ should be missing. We can test that
prediction in another link. Section~\ref{sec:codegree} turns this
comparison into a four-vertex count on the residual links and
describes the two plane constructions.

Section~\ref{sec:stability} proves the Goldwasser bound
(Theorem~\ref{thm:plane}) without Szemer\'edi's regularity lemma.
Weighting the count
cancels a variance term and gives Lemma~\ref{lem:stability}.
In Section~\ref{sec:separation} we apply this lemma inside the
vertex links of a $4$-graph. A six-vertex count shows why those
links cannot all approach the threshold.

Section~\ref{sec:converse} extracts a plane from $s$ representatives.
For ordinary density the input is Lemma~\ref{lem:stability}.
For positive codegree we retain the deficit in Luo's two-graph
pairing argument, which works for every $t\ge3$. This proves
Theorem~\ref{thm:plane-converse} and Corollary~\ref{cor:finite}.
Three further samples give the edit bounds in
Corollaries~\ref{cor:edit} and~\ref{cor:linear}, including the
optimal linear rate for positive codegree.

Section~\ref{sec:checks} describes the Lean~4 formalization and
independent finite checks. Section~\ref{sec:all} returns to the
full links to prove the intermediate bounds of
Theorem~\ref{thm:all} and compare them with $U(r,q)$.

\section{Preliminaries}\label{sec:prelim}

We shall pass repeatedly between a hypergraph and its links.
Sampling with replacement puts all these counts on the same
probability space, even when we discard part of a link. A greedy
partition then measures how far each remaining graph is from a
balanced complete multipartite graph. We end by comparing two
links on the same four vertices.

\subsection{Limits, links and blow-ups}

Both restrictions on ordinary density pass to induced subgraphs.
A uniform subset of any smaller admissible order has expected
density equal to the original density. Hence both maxima are
nonincreasing in $n$ and have limits.

For positive codegree we pass from small examples to large ones.
An \emph{independent blow-up} replaces each vertex by a class
and each edge by all choices of one vertex from each of its
classes. Every two vertices of a daisy lie in an edge, whereas
no edge of the blow-up uses a class twice. A daisy in the blow-up
would therefore project injectively to one in the original graph.

In a balanced independent blow-up with equal class size $b$, every positive $(r-1)$-codegree
is multiplied by $b$. Given an example on $m$ vertices and $n\ge m$, take
$b=\lfloor n/m\rfloor$ and pad with isolated vertices. As $n$ tends
to infinity, $b/n$ tends to $1/m$. Thus the liminf of the normalized
maxima is at least $\delta^+_{r-1}/m$ for every such example. It follows
that the limit exists and equals the supremum over all finite examples.

For $3\le j\le r$, every $(r-j)$-link in a daisy-free $r$-graph is $D_{j,t+1}$-free, by
adjoining its center to a putative core. Its average density over all centers equals
the original density by double counting. Taking a center in an edge gives a nonempty
link, and each positive $(j-1)$-codegree there equals the codegree of the corresponding
$(r-1)$-set before taking the link. This natural link has vertex set $V$ minus the
center, hence $n-r+j$ vertices. Thus
\[
 \pi_r\le\pi_j,\qquad
 \gamma^+_{r-1}(D_{r,t+1})\le\gamma^+_{j-1}(D_{j,t+1}).
\]

We also have $\pi_{\mathrm{link}}(t)\le\pi_3$ since $t$-partite graphs contain no $K_{t+1}$.

\paragraph{Ordered sampling.}
Unless stated otherwise, all sampled vertices are independent and uniform on the entire
vertex set $V$, with measure $\mu$. Repeated coordinates make an edge indicator zero.
For ordered sampling we extend each natural link to the ambient set $V$ by adjoining
all vertices of its center as isolates. In particular, each vertex link in
Section~\ref{sec:separation} initially has $n$ vertices. In a $3$-graph write $I(x,y,z)$ for the edge
indicator, $M=1-I$, and
\[
\begin{gathered}
 q_{xy}=\mathbb{E}_z M(x,y,z),\quad
 d_x=\mathbb{E}_{y,z} I(x,y,z),\\
 \bar d=\mathbb{E}_x d_x=6e(\mathcal H)/n^3,\qquad \rho=\pi_3.
\end{gathered}
\]

Here $d_x=2\deg(x)/n^2$. In general the ordered density of an $r$-graph
is $r!\,e(\mathcal H)/n^r$. It has the same limit as ordinary density
as $n\to\infty$ with uniformity fixed.

Blow-ups give a useful finite form of the limiting bound. For
any finite daisy-free 3-graph and nonnegative weights $w$ with $\mathbb{E} w=1$,
\begin{equation*}
 \mathbb{E}_{x,y,z} I(x,y,z)w_xw_yw_z\le\rho.
 \tag{W}\label{eq:weighted}
\end{equation*}

Indeed, approximate the proportions $w_x/n$ by class proportions in independent
blow-ups of increasing order. The displayed expression is the limit of their ordered
densities. Zero proportions can be omitted. In particular, every induced graph on $m>0$
vertices has $6e/m^3\le\rho$, even for bounded $m$.

\paragraph{Cloning.} Hou et al.~\cite[Lemma~3.1]{HHLZZ} show that for $t\ge2$ an
extremal $D_{3,t+1}$-free 3-graph satisfies
$\Delta(\mathcal H)-\delta(\mathcal H)\le n-2$ (for $n\ge2$). Replace a minimum-degree
vertex by an independent clone of a distinct maximum-degree vertex. If the vertices are
$y$ and $x$, respectively, the gain is
$\Delta(\mathcal H)-\delta(\mathcal H)-d_{\mathcal H}(\{x,y\})$. By extremality this is
nonpositive, and the pair has at most $n-2$ completions. Consequently along any
extremal sequence,
\[
 \max_x |d_x-\rho|=o(1)
\]
by the bound on the spread and convergence of the mean. All limits in the number of
vertices keep $r$ and $t$ fixed. Asymptotics in $t$ are stated separately and concern
the resulting limiting densities.

\subsection{Greedy partition lemma}

Let $G$ be a $K_{t+1}$-free graph on $U\subseteq V$, $u=\mu(U)$. In a partition into
$t$ possibly empty parts of masses $s_i$, let $b$ be the ordered probability of an edge
inside a part and $m$ that of a missing pair across parts. Put
\[
 p=(1-a)u^2-2e(G)/n^2,\qquad v=\sum_i(s_i-au)^2.
\]

Here $p$ is the shortfall from the Tur\'an bound and $v$ measures
the imbalance of the parts. The crossing mass is
$u^2-\sum_i s_i^2=(1-a)u^2-v$. Subtracting $m$ and adding $b$
gives the edge mass, so $m+v=p+b$.

We use the greedy degree argument from F\"uredi's proof of the stability
theorem \cite[proof of Theorem~1, Eq.~(4)]{Fur}. We retain the partition
variance $v$ and the pointwise pivot inequality needed in Section~\ref{sec:stability}.

\begin{lemma}[Greedy partition]\label{lem:greedy}
There is a partition satisfying
\begin{equation*}
 b+v\le p,\qquad m+v\le2p.
 \tag{G}\label{eq:greedy}
\end{equation*}

If the original minimum degree on $U$ is at least $cn$, each nonempty part of this
partition has mass at most $u-c$.
\end{lemma}

\begin{proof}
In the current nonempty induced graph $R$ choose a maximum-degree pivot $z$, take
$B=N_R(z)$ and make $A=V(R)\setminus B$ the next part. Continue on $B$. Its clique
number drops by at least one because every clique there extends by $z$. Hence at most
$t$ parts are needed. As every vertex of $A$ has degree at most $|B|$,
\[
 2e_R(A)+e_R(A,B)\le |A||B|.
\]

Thus at each step there are at least twice as many missing pairs
between the two sets as edges inside the new part. Each internal
edge and each missing cross-pair occurs at exactly one step.
Multiplying both counts by $2/n^2$ gives $m\ge2b$. The identity above
proves \eqref{eq:greedy}. Every part consists of original nonneighbors of its pivot in
$U$, counting the pivot itself, proving the size claim.
\end{proof}

F\"uredi's stability theorem \cite[Theorem~1]{Fur}, also stated in
\cite[Theorem~3.2]{HHLZZ}, follows from this construction. For $N\ge t\ge2$, a
$K_{t+1}$-free graph with $e(T_{N,t})-\ell$ edges can be made $t$-partite by deleting
at most $\ell$ edges, where $T_{N,t}$ is the balanced complete $t$-partite graph.
Indeed the greedy construction has at least twice as many missing cross-pairs as
internal edges. The complete crossing graph has at most $e(T_{N,t})$ edges, since
balancing two sizes differing by at least two reduces their sum of squares. The deficit
from $T_{N,t}$ therefore covers all internal edges.

In particular $p\ge0$, and a partition maximizing the number of crossing edges has
$b\le p$ by comparison with \eqref{eq:greedy}, so $m+v\le2p$. We also use weighted
Tur\'an in the following form. In a $K_{\ell+1}$-free graph with nonnegative vertex
weights of total mass $B$ (including the measure factor), the ordered missing mass,
diagonals included, is at least $B^2/\ell$. For equal weights this follows from $p\ge0$
with $t=\ell$. For rational weights replicate vertices proportionally as independent
classes, which cannot enlarge the clique number. Continuity gives real weights.

\subsection{Link partitions and the neighborhood count}\label{subsec:neighborhood}

Let $\mathcal H$ be a $D_{3,t+1}$-free $3$-graph. We shall often
set aside vertices before partitioning a link. For each center $x$
partition the remaining set $U_x$ in $L(x)$ and use subscripts $x$
for the preceding parameters. Unsubscripted $b,m,v,p$ denote their averages. Let $C_x(y,z)$
mean that both vertices belong to the same part, false if either is outside $U_x$.
Write $s_{xy}$ for the mass of the part of $y$, zero outside $U_x$. Let $B^x$ and $M^x$
denote respectively internal edges and missing cross-pairs in the residual link, both
restricted to $U_x^2$.

Fix $x,w$ with $w\in U_x$. The completions of this pair are
neighbors of $w$ in the first link and of $x$ in the second.
In each part other than that of $w$, select any subset of the
vertices $y$ with $I(x,y,w)=1$ and call its members eligible. The graph $L(w)$ induced on each such
subset is $K_t$-free, since a $K_t$ there extends by $x$ in $L(w)$. If the eligible
masses with nonnegative weights $f_y$ are $R_i$, the mass weighted by $f_yf_z$ over
$y,z$ of lying in the same eligible part with $M(w,y,z)=1$ is at least
\begin{equation*}
 \frac{\sum_i R_i^2}{t-1}\ge\frac{(\sum_i R_i)^2}{(t-1)^2}.
 \tag{N}\label{eq:neighborhood}
\end{equation*}

The first inequality is weighted Tur\'an and the second is Cauchy--Schwarz on the $t-1$
available parts.

Thus a large supply of eligible vertices forces many pairs in a
single part at $x$ that are missing in the link of $w$. For any
choice of these link partitions define the four-vertex event
\[
 E_*=\{C_x(y,z),\ \neg C_x(y,w),\quad
 I(x,y,w)=I(x,z,w)=1,\ M(w,y,z)=1\}.
\]

\section{Residual links and plane constructions}\label{sec:codegree}

In a blow-up of a plane, two vertices may share a link part for
two reasons. They may represent the same point, or two distinct
points on a line through the center. We model the first possibility
by marking certain pairs as exceptional and partitioning what
remains of each link. The four-vertex count separates the
contributions of the two kinds of pairs.

\subsection{A common four-vertex count}\label{subsec:shared}

Let $\mathcal H$ be a $D_{3,t+1}$-free $3$-graph, and let $A_{xy}=A_{yx}\in\{0,1\}$ mark exceptional pairs, including the diagonal. Write
\[
\begin{gathered}
 N_{xy}=1-A_{xy},\quad H_x=\{y:A_{xy}=1\},\\
 U_x=V\setminus H_x,\quad h_x=\mu(H_x),\quad u_x=1-h_x.
\end{gathered}
\]

Call pairs with $N_{xy}=1$ normal. Apply the greedy construction of Lemma~\ref{lem:greedy} in $L(x)[U_x]$. Assume $u_x>0$,
$s_{xy}\le S$, and $q_{xy}\le\theta$ for normal pairs. We now use the event
\[
 E=E_*\cap\{N_{xy}N_{xz}N_{xw}N_{yw}N_{zw}=1\},
\]
where $C_x$ in $E_*$ uses this residual partition. Only $yz$ can
be exceptional. We call it the \emph{opposite pair} since we
first fix $x,w$ and then choose $y,z$ among their completions.
For nonnegative weights $f$ let $P=\mathbb{E}[f_yf_z\mathbf{1}_E]$, and $P_x$ its
conditional version at $x$. Define the unnormalized contributions
\[
\begin{aligned}
 P_{\mathrm{normal}}&=\mathbb{E}[f_yf_z\mathbf{1}_E N_{yz}],&
 P_{\mathrm{exceptional}}&=\mathbb{E}[f_yf_z\mathbf{1}_E A_{yz}],\\
 P_{\mathrm{normal}}^{(0)}&=\mathbb{E}[\mathbf{1}_E N_{yz}],&
 P&=P_{\mathrm{normal}}+P_{\mathrm{exceptional}}.
\end{aligned}
\]

\paragraph{Counting from the centers.}
For $w\in U_x$ define
\[
 R_{xw}=\mathbb{E}_y f_y N_{xy}N_{yw}
          \mathbf{1}_{\neg C_x(y,w)} I(x,y,w),
\]
and set it to zero otherwise. Applying \eqref{eq:neighborhood} to these eligible
vertices and then Cauchy--Schwarz on $U_x$ gives
\begin{equation*}
 P_x\ge\frac{\mathbb{E}_w N_{xw}R_{xw}^2}{(t-1)^2}
 \ge\frac{(\mathbb{E}_w N_{xw}R_{xw})^2}{u_x(t-1)^2}.
 \tag{P}\label{eq:conditional}
\end{equation*}

Indeed
$(\mathbb{E}_w N_{xw}R_{xw})^2\le(\mathbb{E}_w N_{xw})(\mathbb{E}_w N_{xw}R_{xw}^2)$.
The division by $u_x$ changes the fourth power of $u_x$ into the cubic moment below.

\paragraph{Counting from a normal opposite pair.}
When the opposite pair is normal, the partition at $y$ must
make an error or expose one at $x$. Table~\ref{tab:normal}
splits $P_{\mathrm{normal}}^{(0)}$ into three cases according to
which vertices share the part of $z$ at $y$.

\begin{table}[htbp]
\centering
\caption{Contributions to the unweighted probability $P_{\mathrm{normal}}^{(0)}$.}\label{tab:normal}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}clcc@{}}
\toprule
Row & Condition in $E$ with $N_{yz}=1$ & Integrate out & Upper bound \\
\midrule
1 & $\neg C_y(x,z)$ & $w$ & $\theta(b+m)$ \\
2 & $C_y(x,z),\ \neg C_y(w,z)$ & $x$ & $Sm$ \\
3 & $C_y(x,z),\ C_y(w,z)$ & $z$ & $Sb$ \\
\bottomrule
\end{tabular}
\end{table}

In the first row the two links disagree about $xyz$. According
as it is present or missing, we have either $(y,z)\in B^x$ or $(x,z)\in M^y$, and the missing
$wyz$ costs at most $\theta$ given $x,y,z$. In the second row $(w,z)\in M^y$ and $x$
must be in the part of $z$. In the third, $(x,w)\in B^y$ and $z$ must share their part.
The five pairs required to be normal in $E$, together with $N_{yz}$,
ensure that all these comparisons take place in the required
residual links. Thus
\begin{equation*}
 P_{\mathrm{normal}}\le\|f\|_\infty^2(\theta+S)(b+m)
 \le 3\|f\|_\infty^2(\theta+S)p.
 \tag{Q}\label{eq:normal}
\end{equation*}

\subsection{Two blow-ups of a projective plane}\label{subsec:examples}

Both constructions in \cite[\S2, pp.~4--5]{HHLZZ} use the same
rule across point classes. They differ only inside the classes
(Figure~\ref{fig:daisy}).
The codegree example of \cite[Theorem~1.4]{HHLZZ} in dimension three
comes from the basis construction of Ellis, Ivan and Leader
\cite[proof of Theorem~5]{EIL}. The recursive example of
\cite[Theorem~1.1]{HHLZZ} is Goldwasser's construction
\cite[\S3, item~12, p.~11]{MPS}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,line cap=round,line join=round,
  every node/.style={font=\small,inner sep=2pt},
  pt/.style={circle,draw=ink,fill=ink,inner sep=0pt,minimum size=5pt}]
  \node at (3.45,4.05) {(a) The daisy $D_{r,t+1}$};
  \node at (11.6,4.05) {(b) Noncollinear triples in $\mathrm{PG}(2,2)$};
  \draw[ink!35] (7.2,-.95) -- (7.2,4.28);
  \coordinate (Y) at (3.64,2.96);
  \coordinate (Z) at (3.64,.4);
  \coordinate (U) at (6.2,2.96);
  \coordinate (V) at (6.2,.4);
  \fill[ink!10] (1.1,2.26) -- (Y) -- (Z) -- (1.1,1.10) -- cycle;
  \draw[ink!65] (1.1,2.26) -- (Y) (1.1,1.10) -- (Z);
  \draw[fill=ink!10,thick] (1.1,1.68) ellipse (1.02 and .58);
  \node at (1.1,1.68) {$S$};
  \node at (1.1,.67) {$|S|=r-2$};
  \draw[ink!65,semithick] (Y) -- (U) -- (V) -- (Z) -- (U) (Y) -- (V);
  \draw[very thick] (Y) -- (Z);
  \foreach \p in {Y,Z,U,V} \node[pt] at (\p) {};
  \node[above=3pt] at (Y) {$y$};
  \node[below=3pt] at (Z) {$z$};
  \node at (4.92,3.42) {$K_{t+1}$};
  \node at (3.45,-.82) {One edge is $S\cup\{y,z\}$.};
  \begin{scope}[shift={(10.2,.07)}]
    \coordinate (X) at (0,3.12);
    \coordinate (A) at (-1.8,0);
    \coordinate (C) at (1.8,0);
    \coordinate (Ap) at ($(X)!.5!(A)$);
    \coordinate (Cp) at ($(X)!.5!(C)$);
    \draw[ink!55,semithick] (A) -- (C) (A) -- (Cp) (C) -- (Ap)
      (0,1.04) circle (1.04);
    \draw[thick] (A) -- (X) -- (C) (X) -- (0,0);
    \node[pt,minimum size=6pt] at (X) {};
    \node[above=3pt] at (X) {$x$};
    \node[pt,label=left:$a$] at (A) {};
    \node[pt,label=left:$a'$] at (Ap) {};
    \node[pt,rectangle,label=below:$b$] at (0,0) {};
    \node[pt,rectangle] at (0,1.04) {};
    \node at (.26,.55) {$b'$};
    \node[pt,fill=white,thick,label=right:$c$] at (C) {};
    \node[pt,fill=white,thick,label=right:$c'$] at (Cp) {};
    \draw[-{Stealth[length=5pt]},semithick] (.19,3.12)
      to[out=0,in=135] (3.42,2.39);
    \node at (3.97,3.16) {class of $x$};
    \begin{scope}[shift={(3.78,.72)},scale=.42]
      \draw[dashed,ink!55] (0,1.04) circle (2.48);
      \draw (-1.8,0) -- (0,3.12) -- (1.8,0) -- cycle
        (-1.8,0) -- (.9,1.56) (1.8,0) -- (-.9,1.56)
        (0,3.12) -- (0,0) (0,1.04) circle (1.04);
      \foreach \p/\q in {-1.8/0,1.8/0,0/0,0/1.04,0/3.12,-.9/1.56,.9/1.56}
        \node[pt,minimum size=2.5pt] at (\p,\q) {};
    \end{scope}
  \end{scope}
  \node at (11.6,-.82) {Parts of $L(x)$ are $\{a,a'\},\{b,b'\},\{c,c'\}$.};
\end{tikzpicture}
\caption{The two link conditions for $t=3$. On the left, every pair
of leaves completes the core. On the right, the circle is the seventh
line. Each line through $x$ gives one independent pair in the link,
so the link is $3$-partite and contains no $K_4$. Goldwasser repeats
the construction inside every point class, as illustrated for $x$.}
\label{fig:daisy}
\end{figure}

\paragraph{The plane.}
For $q=t-1$ a prime power, take a field of order $q$. For completeness, when $q=p^m$
with $p$ prime, split $X^q-X$ over $\mathbb{F}_p$ by successively adjoining roots via
quotients by irreducible factors. Its derivative is $-1$, so there are $q$ distinct
roots. They form a field since $x\mapsto x^q$ preserves addition and multiplication in
characteristic $p$ and commutes with inversion on nonzero elements.

In $\mathrm{PG}(2,q)$ the points are one-dimensional subspaces of $\mathbb{F}_q^3$ and
lines are two-dimensional subspaces. There are $v=(q^3-1)/(q-1)=q^2+q+1$ points. Each
line has $q+1$ points by the same count in dimension two. Two points span their unique
line, and the quotient by a point has dimension two, giving $q+1$ incident lines.

Now take any projective plane of order $q=t-1$. We need only the incidence properties
above. In particular, the $q+1$ lines through any point partition the remaining points
into sets of size $q$, so $v=q^2+q+1$.

\paragraph{Independent classes.}
In the 3-graph $P_q$ of noncollinear triples each pair has $v-(q+1)=q^2$ completions.
After removing the isolated center, the link of a point is the complete $(q+1)$-partite
graph whose parts are the incident lines with that point removed. In a \emph{balanced
independent blow-up} with class size $b$, all positive pairs have $bq^2$ completions,
so the normalized minimum is $q^2/v=c_*$. Together with Luo's bound \cite[Theorem~2]{Luo}, this gives
$\gamma^+_2(D_{3,t+1})=c_*$ for every such plane. In the field model, grouping
nonzero vectors by their one-dimensional subspaces identifies the graph of independent
triples with the blow-up for $b=q-1$.

\paragraph{Recursive classes.}
For ordinary density we can add edges inside each class without
using any extra colors. Goldwasser's recursive construction on
$v^j$ vertices uses $v$ equal classes with the
crossing triples prescribed by $P_q$, then recurses in each class down to singletons.
There are no edges meeting exactly two classes. Each vertex link is a disjoint union of
its internal recursive link and the external link colored by the incident lines, so the
same $t$ colors suffice by induction. As $6e(P_q)=v(v-1)q^2$, the ordered densities
obey
\[
 R_0=0,\qquad R_j=\frac{(v-1)q^2}{v^2}+\frac{R_{j-1}}{v^2}.
\]

The geometric series converges to $q^2/(v+1)=\rho_*$. This supplies both lower bounds
in Theorem~\ref{thm:plane} whenever the plane exists.

\section{The Goldwasser bound}\label{sec:stability}

In the plane construction, two vertices in the same point class
have many missing completions, yet every vertex outside the class
sees them in the same part of its external link. We compare two
counts of the four-vertex event to show that this pattern persists
near equality. Weighting the opposite pair offsets variation in
the sizes of the exceptional neighborhoods.
The resulting finite estimate, Lemma~\ref{lem:stability}, proves
Theorem~\ref{thm:plane} and still applies to the restricted links
needed for Theorem~\ref{thm:separation}.

Figure~\ref{fig:extraction} locates this estimate in the proof of
the converse. For positive codegree a different count suffices.
The links at the ends of a covered pair can be compared on exactly
the same set of completions. Keeping the deficit in that comparison
controls the errors in the link partitions directly. Both arguments
use local counts and a bounded sample of representatives, so neither
requires Szemer\'edi's regularity lemma.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,line cap=round,line join=round,
  every node/.style={font=\small,inner sep=2pt},
  dot/.style={circle,fill=ink,inner sep=0pt,minimum size=4.5pt},
  flow/.style={-{Stealth[length=5pt]},semithick}]
  \node at (2.56,4.66) {Ordinary density, $t\ge32$};
  \coordinate (x) at (1.03,3.58);
  \coordinate (w) at (4.09,3.58);
  \coordinate (y) at (2.56,4.18);
  \coordinate (z) at (2.56,2.98);
  \filldraw[fill=ink!10] (x) -- (y) -- (w) -- (z) -- cycle;
  \draw[thick] (x) -- (w);
  \node[dot,label=left:$x$] at (x) {};
  \node[dot,label=right:$w$] at (w) {};
  \node[dot] at (y) {};
  \node at (2.90,4.24) {$y$};
  \node[dot] at (z) {};
  \node at (2.90,2.93) {$z$};
  \node at (2.56,2.56) {Weight the pair $y,z$ in $E$.};
  \draw[ink!35] (.15,2.19) -- (4.97,2.19);
  \node at (2.56,1.79) {Positive codegree, $t\ge3$};
  \node (lx) at (.55,.91) {$L(x)$};
  \node (ly) at (4.57,.91) {$L(y)$};
  \draw[fill=ink!7] (2.56,.91) ellipse (.86 and .38);
  \foreach \i in {2.02,2.38,2.74,3.1} \node[dot] at (\i,.91) {};
  \draw[flow] (lx.east) -- (1.62,.91);
  \draw[flow] (ly.west) -- (3.5,.91);
  \node at (2.56,.13) {Pair the links on completions of $xy$.};
  \draw[flow] (4.8,3.58) to[out=0,in=145] (6.14,2.85);
  \draw[flow] (5.14,.91) to[out=0,in=215] (6.14,1.63);
  \node at (8.14,4.66) {Point classes};
  \node at (8.14,4.07) {$s=q^2+q+1$};
  \foreach \xx/\yy/\lab in {7/2.92/x,9.28/2.92/y,7/1.43/z} {
    \begin{scope}[shift={(\xx,\yy)}]
      \draw[fill=ink!7] (0,0) ellipse (.82 and .46);
      \foreach \u/\v in {-.5/.1,-.23/.31,.3/.3,.55/-.05,.15/-.32,-.39/-.24}
        \fill[ink!50] (\u,\v) circle (1.7pt);
      \node[dot,minimum size=6pt] at (0,0) {};
      \node[above] at (0,.46) {$H_{\lab}$};
    \end{scope}
  }
  \node at (9.28,1.43) {$\cdots$};
  \node at (8.14,.48) {Choose one representative};
  \node at (8.14,.05) {from each class.};
  \draw[flow] (10.2,2.25) -- (11.06,2.25);
  \node at (13.38,4.66) {Lines through $x$};
  \node at (13.38,4.07) {$q=t-1$};
  \foreach \h in {1.05,2.25,3.45} {
    \draw[semithick] (11.65,2.25) -- (15.07,\h);
    \foreach \f in {.44,.95} \node[dot] at ($(11.65,2.25)!\f!(15.07,\h)$) {};
    \node[fill=white,inner sep=1pt] at ($(11.65,2.25)!.70!(15.07,\h)$) {$\cdots$};
  }
  \node[dot,minimum size=6pt,label=left:$x$] at (11.65,2.25) {};
  \node[above] at (13.15,2.92) {$y$};
  \node[above] at (14.90,3.53) {$z$};
  \node at (14.56,1.73) {$\vdots$};
  \node at (13.38,.48) {A missing triple $xyz$};
  \node at (13.38,.05) {puts $y,z$ on one line.};
\end{tikzpicture}
\caption{Two ways to recover the same geometry at equality.
In the four-vertex test, $xyw$ and $xzw$ are edges (shaded)
and $wyz$ is missing. The pairing argument compares two links on
the completions of a covered pair $xy$.
In both cases the exceptional neighborhoods of suitable representatives
cover all but a vanishing fraction of the vertices, with negligible
overlap. On the representatives the incidence rule is exact.
For $q=6$ Bruck--Ryser rules out the plane, so the positive
codegree bound is strict.}
\label{fig:extraction}
\end{figure}

Every terminating decimal below denotes an exact rational. Assume $t\ge32$ and put
\[
\begin{gathered}
 A_0=1/32,\quad H=.00945,\quad S=.0755,\\
 \theta_-=.1394,\quad\theta_+=.13941,\quad \epsilon=10^{-7},\\
 \delta_0=2A_0^2+\epsilon=.001953225.
\end{gathered}
\]

For $0<a\le A_0$, $k=1-a+a^2$ decreases with $a$, while $a^2/k$ and $2a^2/(1-a)$ increase. Thus
\[
 k\ge K_0=993/1024,\qquad h_*\le h_0=1/993,\qquad
 \lambda:=\frac{2a^2}{1-a}=\frac{2}{t(t-1)}\le1/496.
\]

Consider a daisy-free 3-graph with $\delta_x:=1-a-d_x\le2a^2+\epsilon$ at every vertex.
Use the setup of Section~\ref{subsec:shared} with any symmetric binary labels satisfying
\[
 A_{xy}=1\ \Longrightarrow\ q_{xy}\ge\theta_-,
 \qquad N_{xy}=1\ \Longrightarrow\ q_{xy}\le\theta_+.
\]

The diagonal is necessarily exceptional. For Theorem~\ref{thm:plane}
we can simply use the threshold $\theta=.139405$. The small interval
between the cutoffs lets us keep the original labels after deleting
vertices in the proof of Theorem~\ref{thm:separation}. Throughout, $\rho=\pi_3$ is the limiting
density used in \eqref{eq:weighted}.

\subsection{Exceptional neighborhoods and residual partitions}

First we bound the size of each exceptional neighborhood. Removing
too many vertices of low degree from a link would leave a graph
denser than Tur\'an's theorem permits. If $h_x\ge H$, choose $0\le w_y\le A_{xy}$ with $\mathbb{E}_y w_y=H$, using a
fractional last vertex if needed. Apply weighted Tur\'an in $L(x)$ with complementary
weights $1-w_y$. We get
\[
\begin{aligned}
 a(1-H)^2&\le a+\delta_x-2\mathbb{E}_y w_yq_{xy}
      +\mathbb{E}_{y,z} w_yw_z M(x,y,z)\\
 &\le a+\delta_x-2\theta_-H+H^2.
\end{aligned}
\]

Rearranging gives the contradiction
\begin{equation}\label{eq:cutoff}
\begin{aligned}
 \delta_0\ge\delta_x&\ge H(2\theta_--2a-(1-a)H)\\
 &\ge H(2\theta_--2A_0-H)=.0019547325>\delta_0.
\end{aligned}
\end{equation}

Having excluded $h_x\ge H$, we may use $h_x<H$ throughout.
Now remove the entire exceptional set. The missing mass on
$U_x^2$ is $au_x^2+p_x$.
Inclusion--exclusion gives
\[
 a+\delta_x=au_x^2+p_x+2\mathbb{E}_y A_{xy}q_{xy}
 -\mathbb{E}_{y,z}A_{xy}A_{xz}M(x,y,z).
\]

Hence $0\le p_x\le\delta_x-h_x(2\theta_--2a-(1-a)h_x)\le\delta_0$, since the bracket is
positive. By \eqref{eq:greedy},
\begin{equation}\label{eq:parts}
\begin{gathered}
 b_x+v_x\le p_x,\quad m_x=p_x-v_x+b_x\le2(p_x-v_x),\\
 s_{xy}\le au_x+\sqrt{v_x}\le A_0+\sqrt{\delta_0}<S.
\end{gathered}
\end{equation}

Indeed $S>A_0$ and $(S-A_0)^2=.0019580625>\delta_0$.

\subsection{Disagreements and exceptional triangles}

If the exceptional sets were point classes, exceptionality would
be transitive and no residual partition would split a class.
We measure these two failures by $L$ and $D$, respectively. Define
\[
\begin{aligned}
 D&=\Pr(A_{yz}N_{xy}N_{xz}=1,\ \neg C_x(y,z)),\\
 L&=\mathbb{E} A_{yz}A_{yw}N_{zw},\\
 \alpha&=\mathbb{E} A_{yz}N_{yw}N_{zw}I(w,y,z),\qquad J=\mathbb{E} h_x^2.
\end{aligned}
\]

The exceptional pair in $\alpha$ crosses the partition at $w$ or gives an internal edge
there. Hence
\begin{equation}\label{eq:alpha}
 \alpha\le D+b\le D+p.
\end{equation}

\paragraph{Open wedges.}
To control $L$ we use the same partition as in \eqref{eq:alpha}.
An open wedge counted by $L$ has exceptional pairs $yz,yw$ and normal pair $zw$. For
such a wedge the chance that $x$ fails normality to one of the three vertices is at
most $3H$. If all are normal to $x$, either an exceptional pair crosses the partition
at $x$ or transitivity gives $C_x(z,w)$. For the latter,
\[
 \Pr_x(C_x(z,w))\le q_{zw}+\Pr_x((z,w)\in B^x)
 \le\theta_++\Pr_x((z,w)\in B^x).
\]

Each crossing error integrates to at most $HD$ by retaining only membership in $H_y$
for the other endpoint. For the internal edge error, $y$ lies in $H_z\cap H_w$ of mass
at most $H$, so the contribution is at most $Hb$. Consequently
\begin{equation}\label{eq:wedge}
\begin{gathered}
 (1-\theta_+-3H)L\le2HD+Hp,\\
 L\le\frac{H(2D+p)}{.83224},\qquad 1-\theta_+-3H=.83224.
\end{gathered}
\end{equation}

\paragraph{Edges with three exceptional pairs.}
If exceptionality were transitive, we could bound the edges inside
each class using \eqref{eq:weighted}. We can still average over
exceptional neighborhoods, provided we account for overlaps.
Let $e_i$ be the ordered probability of an edge with exactly $i$ exceptional pairs. We claim
\begin{equation}\label{eq:triangles}
 e_3\le\rho J+3L.
\end{equation}

For every $x$, \eqref{eq:weighted} applied to the induced graph on $H_x$ bounds
$\Pr_{y,z,w}(y,z,w\in H_x,\ I(y,z,w)=1)$ by $\rho h_x^3$. Divide by $h_x$ and average.
Here $x\in H_x$ because $q_{xx}=1$. Equivalently, a quotient with $h_x=0$ would
contribute zero. The resulting average is at most $\rho J$ and counts each edge $yzw$
with weight
\[
 W(y,z,w)=\int_{H_y\cap H_z\cap H_w}\frac{d\mu(x)}{h_x}.
\]

Compare with $1=\int_{H_y}d\mu(x)/h_y$. On the intersection,
$1/h_y-1/h_x\le(h_x-h_y)_+/h_y^2$, so
\[
 1-W(y,z,w)\le
 \frac{\mu(H_y\setminus H_z)+\mu(H_y\setminus H_w)}{h_y}
 +\frac{\int_{H_y}(h_x-h_y)_+\,d\mu(x)}{h_y^2}.
\]

Integrate against the event defining $e_3$. In the first numerator term integrate $w$
with only $w\in H_y$ retained, canceling $h_y$. This leaves at most
$\mathbb{E}_{y,z}A_{yz}\mu(H_y\setminus H_z)=L$. The second term is identical with
$z,w$ interchanged. For the last term integrate $z,w\in H_y$ to cancel $h_y^2$ and use
$(h_x-h_y)_+\le\mu(H_x\setminus H_y)$. The result is at most
$\mathbb{E}_{x,y} A_{xy}\mu(H_x\setminus H_y)=L$. Nonnegative weights on all other
edges can be discarded. This proves \eqref{eq:triangles}.

\paragraph{Recovering the total density.}
The mean residual edge mass is $e_0+e_1/3$. Indeed, an edge
with a single exceptional pair survives only in the residual
link centered opposite that pair. Also $e_1=3\alpha$ and $e_2\le3L$. Thus
\begin{equation}\label{eq:residual}
 \bar d-\rho J\le (1-a)\mathbb{E} u_x^2-p+2\alpha+6L.
\end{equation}

For $u=1-h$,
\[
\begin{gathered}
 \rho_*=\frac{(1-a)u_*}{1+h_*},\quad
 1-a+\rho_*=\frac{2(1-a)}{1+h_*},\\
 (1-a)u^2-\rho_*(1-h^2)=-(1-a+\rho_*)u(h-h_*).
\end{gathered}
\]

Writing $\Delta_x=h_x-h_*$, substitution in \eqref{eq:residual} gives
\begin{equation}\label{eq:mean}
\begin{aligned}
 (1-a)\mathbb{E}[u_x\Delta_x]
 &\le (1+h_*)\left(\alpha-\frac p2+3L\right)+\mathcal E,\\
 \mathcal E&=\frac{1+h_*}{2}\big[(\rho-\bar d)-(\rho-\rho_*)(1-J)\big].
\end{aligned}
\end{equation}

The term $\rho-\bar d$ keeps track of the finite graph's distance from the limiting
extremal density.

\subsection{A weighted four-vertex count}

An unweighted count favors vertices with large exceptional
neighborhoods. To correct for this bias we give such vertices
slightly less weight, centering the correction at the mean. Set
\[
\begin{gathered}
 \bar h=\mathbb{E} h_y,\quad \bar u=1-\bar h,\quad
 g_y=h_y-\bar h,\quad \sigma^2=\mathbb{E} g_y^2,\\
 \gamma=.53,\quad f_y=1-\gamma g_y,\quad F_0=1+\gamma H.
\end{gathered}
\]

We choose $\gamma=.53$ to cancel the positive variance bias in
\eqref{eq:bias} while keeping $(1-\gamma H)^2$ above $.99$ by
$.00000808507225$.
We have $0<1-\gamma H\le f_y\le F_0$ and
$.99<(1-\gamma H)^2\le f_y^2\le F_0^2<1.0101$. Use $E,P$ from Section~\ref{subsec:shared}. Put
\[
 G_x=\mathbb{E}_y N_{xy}g_y(u_x-s_{xy}),\qquad
 \alpha_x=\mathbb{E}_{y,w} N_{xy}N_{xw}A_{yw}I(x,y,w).
\]

Then $\mathbb{E}\alpha_x=\alpha$. The weighted crossing mass before imposing
$I(x,y,w)=N_{yw}=1$ is
\[
 \mathbb{E}_y N_{xy}f_y(u_x-s_{xy})=(1-a)u_x^2-v_x-\gamma G_x.
\]

The first restriction removes missing cross-pairs and the second
removes edges whose opposite pair is exceptional. Together they
cost at most $F_0(m_x+\alpha_x)$. Thus with
$T=\mathbb{E}_w N_{xw}R_{xw}$ and $B=(1-a)u_x^2$, \eqref{eq:parts} yields
$T-B\ge-\gamma G_x-F_0(2p_x+\alpha_x)$. Apply $T^2\ge B^2+2B(T-B)$ in
\eqref{eq:conditional}, valid even for a negative lower bound on $T$. The multiplier
$2B/[u_x(t-1)^2]$ is $\lambda u_x$. We replace $u_x$ by one in the
nonnegative error terms and keep the sign of the last term. This gives
\begin{equation}\label{eq:weighted-lower}
 P\ge a^2\mathbb{E} u_x^3-\lambda F_0(2p+\alpha)
 -\gamma\lambda\mathbb{E}_{x,y}N_{xy}u_xg_y(u_x-s_{xy}).
\end{equation}

\subsection{Normal opposite pairs}

Split $b=b_N+b_A$ according as the pair opposite the center of an internal edge is
normal or exceptional. We sharpen the three estimates in Table~\ref{tab:normal}
underlying \eqref{eq:normal} before weighting. All degree masses use the ambient
measure, including inside a residual set.

\paragraph{The pivot inequality.}
Fix a center $y$ and a vertex $w$ in part $i$ of its residual partition. Write $d(w)$ for the
internal neighbor mass, $r_j(w)$ for the missing neighbor mass in another part $j$, and
$R(w)=\sum_{j\ne i}r_j(w)$. At the step of the greedy construction of Lemma~\ref{lem:greedy} assigning $w$ to part $A$,
the pivot has degree mass $\mu(B)$ in $A\cup B$, where $B$ comprises all later parts.
Maximality gives $d(w)+d_B(w)\le\mu(B)$, so even the missing mass to later parts
dominates $d(w)$. Therefore
\[
 R(w)\ge d(w),\qquad l(w):=R(w)-d(w)\ge0,\qquad
 \int_{U_y}l=m_y-b_y=p_y-v_y.
\]

The missing codegree to $y$ counts missing vertices in $H_y$, in part $i$, and across
parts. Consequently
\[
 q_{yw}\le h_y+s_i-d(w)+R(w)\le H+a+\sqrt{v_y}+l(w).
\]

\paragraph{Row 1.}
If $I(x,y,z)=1$, the internal edge at $x$ has normal opposite pair $yz$.
Integrating $w$ costs at most $\theta_+$, giving $\theta_+ b_N$. Otherwise
$(x,z)\in M^y$ and integrating $w$ costs $q_{yz}$. The remaining
conditions need not be symmetric in $x,z$. We therefore drop them
before interchanging the endpoints in the full set $M^y$, obtaining
\[
 \int_{M^y}q_{yz}=\tfrac12\int_{M^y}(q_{yx}+q_{yz}).
\]

Here both endpoints are normal to $y$. The maximum is at most $\theta_+$ and the
minimum is at most $H+a+\sqrt{v_y}+\sqrt{l(x)l(z)}$. By Cauchy--Schwarz and
nonnegativity,
\[
 \int_{M^y}\sqrt{l(x)l(z)}
 \le\sqrt{m_y}\left(\int_{U_y^2}l(x)l(z)\right)^{1/2}
 =\sqrt{m_y}(p_y-v_y).
\]

\paragraph{Rows 2 and 3.}
We estimate these rows together so that the variance of each part
enters only once. For row 2, fix $y,w$ as above. In part $j\ne i$, $z$ must be a nonneighbor of $w$ and
$x$ a neighbor there, giving at most $r_j(w)(s_j-r_j(w))$. In row 3 let $d_N(w)$ count
internal neighbors $x$ of $w$ with $N_{xw}=1$, as required by $E$. The vertex $z$ is an
internal nonneighbor. This gives at most
$d_N(w)(s_i-d(w))\le d_N(w)(s_i-d_N(w))$.
For $e_j=s_j-au_y$ use
\[
 \zeta(s_j-\zeta)=au_y\zeta+e_j^2/4-(\zeta-e_j/2)^2.
\]

For fixed $w$ the two rows together use each part once. Integration over $w\in U_y$
costs $u_yv_y/4\le v_y/4$ in variance, and the linear terms average to at most
$a(m+b_N)$. Thus the unweighted normal probability satisfies
\begin{equation}\label{eq:normal-raw}
\begin{aligned}
 P_{\mathrm{normal}}^{(0)}\le{}&(\theta_++a)b_N+a m+v/4\\
 &+\mathbb{E}_y\left[
 \tfrac12(\theta_++H+a+\sqrt{v_y})m_y+
 \tfrac12\sqrt{m_y}(p_y-v_y)\right].
\end{aligned}
\end{equation}

\paragraph{Combining the three rows.}
In \eqref{eq:normal-raw}, first bound the positive coefficient of $b_N$ by $\theta_++A_0=.17066$, then use
$b_N\le p-v-b_A$. By \eqref{eq:parts}, $\sqrt{m_y}/2\le\sqrt{\delta_0/2}<.03126$ since
$2(.03126)^2=.0019543752$. Using $m_y\le2(p_y-v_y)$ in the remaining terms gives
\[
\begin{gathered}
 P_{\mathrm{normal}}^{(0)}
 \le .44453(p-v)+\mathbb{E}_y p_y\sqrt{v_y}+v/4-.17066b_A,\\
 .44453=.17066+(\theta_++H+3A_0)+.03126.
\end{gathered}
\]

Pointwise $p_y\sqrt{v_y}\le .0044p_y+.111v_y$ since
$p_y\le\delta_0<4(.0044)(.111)=.0019536$. As $.25+.111-.44453=-.08353$, the weight
bound gives
\begin{equation*}
 P_{\mathrm{normal}}\le 1.0101(.44893p-.0835v-.17066b_A).
 \tag{Q'}\label{eq:normal-sharp}
\end{equation*}

\subsection{Exceptional opposite pairs}

Here the main term comes from an exceptional pair that stays in
one part at the center. We first allow any vertex in a different part from the first
endpoint, then subtract the choices that fail the test $E$.

Within $E$, the vertices $y,z$ are interchangeable since they
share a part at $x$. For exceptional $yz$, the inequality
$f_yf_z\le(f_y^2+f_z^2)/2$ and symmetry let us use $f_y^2$ as
the weight in an upper bound. This step must precede the
enlargement to the asymmetric event
\[
 \mathcal B=\{A_{yz}N_{xy}N_{xw}=1,\ \neg C_x(y,w)\}.
\]

Let $\ell_{yz}=\Pr_{x,w}(\mathcal B\setminus E)$ at fixed exceptional $y,z$ and
$\ell=\mathbb{E}_{y,z} A_{yz}\ell_{yz}$ (zero contribution elsewhere). Subtracting the
loss with weight at least $.99$ gives
$P_{\mathrm{exceptional}}\le\mathbb{E} N_{xy} h_y f_y^2(u_x-s_{xy})-.99\ell$.

Fix an exceptional pair $y,z$ and put
\[
\begin{aligned}
 \eta&=\Pr_w(N_{yw}N_{zw}I(w,y,z)=1),&
 d&=\Pr_x(N_{xy}N_{xz}=1,\ \neg C_x(y,z)),\\
 j&=\Pr_x(N_{xy}A_{xz}=1),&
 c&=\Pr_x(C_x(y,z)),\\
 \beta_{yz}&=\Pr_x((y,z)\in B^x).
\end{aligned}
\]

For a center $x$ with $N_{xy}=1$, the vertex $z$ can share
the part of $y$, lie in another part, or lie outside the residual
link. These are the three disjoint events measured by $c,d,j$, so $c+d+j=1-h_y$. Each edge counted by
$\eta$ either crosses parts or lies inside one, giving
$\eta\le d+\beta_{yz}$. We integrate over exceptional pairs
without renormalizing. Relabeling the vertices gives
\[
 \mathbb{E}_{y,z} A_{yz}(\eta,d,j,\beta_{yz})=(\alpha,D,L,b_A).
\]

Our aim is to bound the loss from below, up to errors that we
can control on average. We compare it with
$U=1.0133\eta+.0658d+.1394j-.172\beta_{yz}$. In the cases measured by $d$ and
$j$, we lose the entire mass $u_x-s_{xy}$ because $C_x(y,z)$
fails. In the case measured by $c$, an edge counted by $\eta$
forces a loss whenever $N_{xw}=1$ and $\neg C_x(y,w)$.

\par\smallskip\noindent\emph{Case $\eta\le.65$.} For the contribution from $c$, independence of $x,w$ gives
an initial mass $c\eta$. Failure of $N_{xw}$ costs at most
$H\eta$ even if we drop the condition defining $c$. Since $yw$
is normal in the event defining $\eta$,
\[
 \Pr_x(C_x(y,w))\le q_{yw}+\Pr_x((y,w)\in B^x)
 \le\theta_++\Pr_x((y,w)\in B^x).
\]

Write $\varepsilon_{yz}$ for the integral of the last probability
over the choices of $w$ counted by $\eta$. Keep $N_{yw}$ and
integrate out $z$, retaining only $A_{yz}$ as a restriction on it.
This gives $\mathbb{E} A_{yz}\varepsilon_{yz}\le Hb_N$, which
also bounds the contribution of this case alone. Therefore
\[
\begin{aligned}
 \ell_{yz}&\ge(1-H-S)(d+j)+c\eta-(H+\theta_+)\eta-\varepsilon_{yz}\\
 &\ge \eta+(1-H-S-\eta)(d+j)-(2H+\theta_+)\eta-\varepsilon_{yz}.
\end{aligned}
\]

The second $H$ bounds $h_y$ in $c\eta$. Since $1-H-S-.65=.26505$ and
$.0133+2H+\theta_+=.17161$, using $\eta\le d+\beta_{yz}$ yields
$\ell_{yz}-U+\varepsilon_{yz}\ge .02764d+.12565j+.00039\beta_{yz}\ge0$.

\par\smallskip\noindent\emph{Case $\eta>.65$.} Here we estimate the loss directly at each center.
In the case measured by $c$, the loss for given $x$ is at least
$\eta-h_x-s_{xy}$. In the other two cases, of total mass $d+j$,
it is $1-h_x-s_{xy}$. Set $e_{xy}=s_{xy}-au_x$. Thus
\begin{equation}\label{eq:large-loss}
\begin{aligned}
 \ell_{yz}&\ge(1-h_y)\eta+(1-\eta)(d+j)-\mathbb{E}_xN_{xy}(h_x+s_{xy})\\
 &\ge(1-H)\eta-(H+a)+(1-\eta)(d+j)-\mathbb{E}_x N_{xy}(e_{xy})_+ .
\end{aligned}
\end{equation}

We have $\eta\le1-\theta_-=.8606$, so $1-\eta\ge.1394$ suffices
for the coefficient of $j$. We need a margin of $.003$ beyond
$U$ to handle the positive part in the last term. For this we use
\[
\begin{gathered}
 (1-\eta-.0658)d+.172\beta_{yz}-.02275\eta\\
 \ge \eta\big(\min(1-\eta-.0658,.172)-.02275\big)
 > H+A_0+.003=.0437.
\end{gathered}
\]

Indeed both coefficients of $d,\beta_{yz}$ are positive. The concave branch
$\eta(1-\eta-.08855)$ has endpoint values $.1699425,.04376151$ on $[.65,.8606]$, and
the increasing branch $.14925\eta$ starts at $.0970125$.

Let $\mathcal T$ be the set of exceptional pairs with $\eta>.65$ and
$\omega=\Pr((y,z)\in\mathcal T)$. For each $x$,
$\mathbb{E}_y N_{xy}e_{xy}^2=\sum_i s_i^x(s_i^x-au_x)^2\le S v_x$.
By Cauchy--Schwarz, then integrating $z$ using $\mathcal T\subseteq\{A_{yz}=1\}$,
\[
 \mathbb{E}\mathbf{1}_{\mathcal T}N_{xy}(e_{xy})_+
 \le\sqrt{\omega\mathbb{E}\mathbf{1}_{\mathcal T}N_{xy}e_{xy}^2}
 \le\sqrt{\omega HSv}\le .003\omega+.060v,
\]
since $HS=.000713475<4(.003)(.060)$. The margin above absorbs $.003\omega$. Combining both
cases and using $Hb_N\le Hp$ proves
\begin{equation*}
 \ell\ge1.0133\alpha+.0658D+.1394L-.172b_A-.00945p-.060v.
 \tag{Loss}\label{eq:exceptional-loss}
\end{equation*}

\subsection{Variance cancellation}

We now see why the weight was needed. Without it the comparison
of the two counts leaves a positive variance term. We first
separate the error due to unequal part sizes, then show that
the weight cancels the variance. Combine the exceptional upper
bound with the signed term from \eqref{eq:weighted-lower} by putting
\[
 K_{xy}=h_y f_y^2+\gamma\lambda u_xg_y,\qquad
 F=\mathbb{E}_{x,y}N_{xy}K_{xy}(u_x-s_{xy}).
\]

We claim
\begin{equation}\label{eq:kernel}
 F\le(1-a)\mathbb{E} h_xu_x^2+1.0011\sqrt{Sv\sigma^2}.
\end{equation}

\paragraph{Unequal parts.}
For $e_{xy}$ from \eqref{eq:large-loss}, $\mathbb{E}_y N_{xy}e_{xy}=v_x$ by summing
over the parts. Also $\mathbb{E} Ne^2\le Sv$, with indices suppressed. Since
\[
 K_{xy}-\bar h=g_y(1-1.06h_y+.2809h_yg_y+.53\lambda u_x),
\]
the parenthesis lies between $1-H(1.06+.2809H)>0$ and $1+.53/496<1.0011$. Hence
$-\mathbb{E} NKe\le1.0011\sqrt{Sv\sigma^2}$ by Cauchy--Schwarz, dropping
$-\bar h v\le0$. Since $u_x-s_{xy}=(1-a)u_x-e_{xy}$, it remains to bound
$\mathbb{E} N K_{xy}u_x$ by $\mathbb{E} h_xu_x^2$.

\paragraph{Bias and correction.}
The unweighted contribution has a positive error. Symmetry of $N$ and
$\mathbb{E}_y N_{xy}=u_x$ give
\begin{equation}\label{eq:bias}
\begin{aligned}
 \mathbb{E} N h_yu_x-\mathbb{E} h_xu_x^2
 &=\tfrac12\mathbb{E} N(h_y-h_x)(u_x-u_y)\\
 &=\tfrac12\mathbb{E} N(h_y-h_x)^2\le\sigma^2.
\end{aligned}
\end{equation}

For the weighted correction let $T_y=\mathbb{E}_x N_{xy}u_x$. As $u_x=\bar u-g_x$,
\[
\begin{gathered}
 T_y-\bar u^2=-\bar u g_y+\mathbb{E}_x A_{xy}g_x,\\
 \mathbb{E}_y(\mathbb{E}_x A_{xy}g_x)^2
 \le H\mathbb{E}_{x,y}A_{xy}g_x^2\le H^2\sigma^2.
\end{gathered}
\]

Thus $\|T-\bar u^2\|_2\le(1+H)\sigma$. Write
$Z_y=h_y(f_y^2-1)=h_y(-1.06g_y+.2809g_y^2)$. Since $\mathbb{E} h_yg_y=\sigma^2$,
\[
 \mathbb{E} Z_y\le-(1.06-.2809H)\sigma^2,\qquad
 |Z_y|\le H(1.06+.2809H)|g_y|.
\]

Separating $\bar u^2$ from $T_y$ and applying Cauchy--Schwarz gives
\[
\begin{aligned}
 \mathbb{E} Z_yT_y
 &\le\big[-(1.06-.2809H)(1-H)^2+H(1.06+.2809H)(1+H)\big]\sigma^2\\
 &\le-\sigma^2,
\end{aligned}
\]
where the coefficient in brackets is strictly less than $-1$.
The resulting inequality also holds at $\sigma=0$. Finally $\mathbb{E} g_y=0$ and
$\mathbb{E} A_{xy}g_y=\sigma^2$ imply
\[
\begin{aligned}
 \mathbb{E} N g_yu_x^2
 &=-\bar u^2\sigma^2-\mathbb{E} A_{xy}g_y(u_x^2-\bar u^2)\\
 &\le[-(1-H)^2+2H]\sigma^2\le0.
\end{aligned}
\]

Here $|u_x^2-\bar u^2|\le2|g_x|$ and $\mathbb{E} A_{xy}|g_xg_y|\le H\sigma^2$ by
$2|g_xg_y|\le g_x^2+g_y^2$. The correction absorbs \eqref{eq:bias}, and the
$\gamma\lambda$ term is nonpositive. Expanding $u_x-s_{xy}=(1-a)u_x-e_{xy}$ now proves
\eqref{eq:kernel}.

\subsection{Closure and stability}

It remains to compare the two main terms. Their difference splits
into a signed mean, already controlled by \eqref{eq:mean}, and a
negative square. We use part of the square to absorb the error
in \eqref{eq:kernel} and keep the rest for stability.

For $\Delta=h-h_*$, $u=1-h$, we have
\[
 (1-a)h-a^2u=k\Delta,\qquad
 u^2\Delta=u_*u\Delta-u\Delta^2,\qquad ku_*=1-a.
\]

Consequently
\[
 (1-a)\mathbb{E} hu^2-a^2\mathbb{E} u^3
 =(1-a)\mathbb{E} u\Delta-k\mathbb{E} u\Delta^2.
\]

Since $\mathbb{E} u\Delta^2\ge(1-H)\mathbb{E}\Delta^2\ge(1-H)\sigma^2$, completing a square gives
\begin{equation*}
 1.0011\sqrt{Sv\sigma^2}\le .98k\mathbb{E} u\Delta^2+.021v.
 \tag{Y}\label{eq:young}
\end{equation*}

Indeed $1.0011^2S<4(.98)(.021)K_0(1-H)$. Combine \eqref{eq:weighted-lower},
\eqref{eq:normal-sharp}, the exceptional upper bound with \eqref{eq:exceptional-loss},
\eqref{eq:kernel} and \eqref{eq:young}. Keeping the coefficients before substituting
\eqref{eq:mean} gives
\begin{equation*}
\begin{aligned}
 0\le{}&(1-a)\mathbb{E} u\Delta-.02k\mathbb{E} u\Delta^2\\
 &+[\lambda F_0-.99(1.0133)]\alpha-.99(.0658)D-.99(.1394)L\\
 &+[1.0101(.44893)+.99H+2\lambda F_0]p\\
 &+[.99(.060)+.021-1.0101(.0835)]v\\
 &+[.99(.172)-1.0101(.17066)]b_A.
\end{aligned}
 \tag{C1}\label{eq:balance}
\end{equation*}

The last two coefficients are $-.00394335$ and $-.002103666$. We have
\[
\begin{gathered}
 1+h_*+\lambda F_0<1.00304<.99(1.0133)=1.003167,\\
 2\lambda F_0<.00406,\quad 3(1+h_*)<3.00303.
\end{gathered}
\]

In particular the $p$ coefficient is bounded above by
$C_p=1.0101(.44893)+H+.00406=.466974193$.
Substituting \eqref{eq:mean} makes the $\alpha$ coefficient negative, leaves the $p$
coefficient at most $C_p-.5$, and bounds the $L$ coefficient by
$C_L=3.00303-.99(.1394)=2.865024$. Use \eqref{eq:wedge} to eliminate $L$. After
clearing its positive denominator, the margins beyond $.00006$ on $D$ and $.00045$ on
$p$ are respectively
\[
\begin{aligned}
 R_D&=.83224(.065142-.00006)-2HC_L=.00001489008>0,\\
 R_p&=.83224(.5-C_p-.00045)-HC_L=.00003641281768>0.
\end{aligned}
\]

\begin{lemma}[Quantitative Stability]\label{lem:stability}
Let $t\ge32$ be an integer and let $\mathcal H$ be a finite $D_{3,t+1}$-free 3-graph on
$n\ge1$ vertices with $1-a-d_x\le2a^2+10^{-7}$ at every vertex. Let $A_{xy}$ be
symmetric binary labels, with $N_{xy}=1-A_{xy}$, satisfying
\[
 A_{xy}=1\ \Longrightarrow\ q_{xy}\ge.1394,\qquad
 N_{xy}=1\ \Longrightarrow\ q_{xy}\le.13941.
\]

Use the greedy partition of Lemma~\ref{lem:greedy} in each $L(x)[U_x]$, where
$U_x=\{y:N_{xy}=1\}$. Write $C_x(y,z)$ for the event that $y,z$
belong to the same part. Set
\[
\begin{aligned}
 D&=\Pr(A_{yz}N_{xy}N_{xz}=1,\ \neg C_x(y,z)),\\
 p&=\mathbb{E}_x\left[(1-a)\mu(U_x)^2-\frac{2e(L(x)[U_x])}{n^2}\right].
\end{aligned}
\]
Put $h_x=1-\mu(U_x)$, $u_x=1-h_x$, $\Delta_x=h_x-h_*$, $J=\mathbb{E} h_x^2$ and
$\rho=\pi_3$. Then
\begin{equation}\label{eq:stability}
 .00006D+.00045p+.02k\mathbb{E} u\Delta^2
 \le\frac{1+h_*}{2}\big[(\rho-\bar d)-(\rho-\rho_*)(1-J)\big].
\end{equation}
Moreover, $h_x<H$ for each $x$, and $\mathbb{E}h_x\ge h_*-p$.
\end{lemma}

\begin{proof}
The pointwise bound follows from \eqref{eq:cutoff}. For the signed
mean, use \eqref{eq:balance} before substituting \eqref{eq:mean}.
Apart from the signed term and the $p$ term, every term on the right
of \eqref{eq:balance} is nonpositive. Hence
\[
 (1-a)\big(u_*\mathbb{E}\Delta-\mathbb{E}\Delta^2\big)
 =(1-a)\mathbb{E}u\Delta\ge -C_p p.
\]
Since $C_p=.466974193<(1-A_0)(1-h_0)\le(1-a)u_*$, this gives
$\mathbb{E}h_x\ge h_*-p$.

After \eqref{eq:mean} is substituted into \eqref{eq:balance}, the bounds above give
\[
 .02k\mathbb{E} u\Delta^2+.065142D+(.5-C_p)p\le\mathcal E+C_L L.
\]

By \eqref{eq:wedge}, the coefficients of $D,p$ after moving the wedge term to the left
are at least $.00006+R_D/.83224$ and $.00045+R_p/.83224$, respectively. Both residuals
are positive. Substituting $\mathcal E$ from \eqref{eq:mean} proves
\eqref{eq:stability}.
\end{proof}

\subsection{Passage to the limiting density}

\begin{proof}[Proof of Theorem~\ref{thm:plane}]
If $\rho>\rho_*$ then
\[
 1-a-\rho<1-a-\rho_*=\frac{2a^2(1-a)}{1-a+2a^2}<2a^2.
\]

By cloning, every sufficiently large extremal graph satisfies the hypothesis on all
$\delta_x$ in this section. Choose $A_{xy}=\mathbf{1}_{\{q_{xy}\ge.139405\}}$ and apply
Lemma~\ref{lem:stability}. In \eqref{eq:stability}, $\bar d\to\rho$ and $1-J\ge1-H^2>0$.
The right side becomes negative, a contradiction. This proves $\pi_3\le\rho_*$. The
link reductions in Section~\ref{sec:prelim} and the recursive example in
Section~\ref{subsec:examples} finish Theorem~\ref{thm:plane}.
\end{proof}

\section{Quantitative separation in higher uniformity}\label{sec:separation}

If a $4$-graph came too close to the plane density, every vertex
link of an extremal example would have nearly the structure found
in Section~\ref{sec:stability}. We fix the labels of triples before
pruning the links, so the same triple carries the same label
wherever we encounter it. On six vertices the resulting partitions
force a particular quadruple to be both present and missing. The
finite-field construction then shows why the exponent in the gap
is sharp (Figure~\ref{fig:gap}).

Throughout this section $t\ge32$ is an integer. By the link reduction it suffices to
prove $\pi_4\le\rho_*-10^{-10}t^{-3}$ for the separation assertion in Theorem~\ref{thm:separation}.

\subsection{Link densities and frozen labels}

Suppose $\pi_4>\rho_*-\xi$, where $\xi=10^{-10}a^3$. Take extremal daisy-free 4-graphs
on $n$ vertices. Cloning as in Section~\ref{sec:prelim} bounds the degree spread by
$\binom{n-2}{2}$, the largest possible pair codegree. Thus the ordered densities
$\ell_i=6\deg(i)/n^3$ of the vertex links $L(i)$ differ by $O(1/n)$ and their mean
$24e/n^4$ tends to $\pi_4$. Each link includes its isolated center and is daisy-free,
so \eqref{eq:weighted} and Theorem~\ref{thm:plane} give the upper endpoint. For all
sufficiently large $n$ and every $i$,
\begin{equation}\label{eq:link-density}
 0\le\rho_*-\ell_i\le\xi.
\end{equation}

Use $I_4$ for the edge indicator and $M_4=1-I_4$. Freeze the original symmetric labels
\[
 A_{ijk}=\mathbf{1}_{\{\mathbb{E}_l M_4(i,j,k,l)\ge\theta\}},\qquad
 N_{ijk}=1-A_{ijk},\qquad \theta=.139405.
\]

Each of the three vertex links reads the same label on the
opposite pair, even on repeated samples. We will use this
symmetry when we change centers.

\subsection{Pruning the vertex links}

The density bound \eqref{eq:link-density} controls an average,
whereas Lemma~\ref{lem:stability} requires a lower bound at every
vertex. We therefore prune each link separately. Delete any
vertex of current ordered degree $d=2\deg/m^2<\rho_*-\epsilon$
on the remaining $m$ vertices and repeat until none remains. By
\eqref{eq:weighted} and Theorem~\ref{thm:plane} the potential $\Phi_m=\rho_*m^3-6e$ is
always nonnegative and starts at most $\xi n^3$. Each deletion gives
\begin{equation}\label{eq:potential}
\begin{aligned}
 \Phi_m-\Phi_{m-1}
 &=3(\rho_*-d)m^2-(3m-1)\rho_*\\
 &\ge 3\epsilon m^2-3m+1>2\epsilon m^2 \quad(m\ge3\cdot10^7).
\end{aligned}
\end{equation}

Indeed, for $m=3\cdot10^7+s$ we have $\epsilon m^2-3m+1=1+3s+\epsilon s^2$. Take
$n\ge6\cdot10^7$. While $m\ge n/2$, \eqref{eq:potential} makes each deletion cost at least $\epsilon n^2/2$. If
there were $\lceil n/2\rceil$ deletions, this cost bound would hold through the last of
those steps. The initial potential could then pay for at most $2\xi n/\epsilon<n/2$
deletions, a contradiction. Writing $\beta$ for the deleted fraction in any one link
and primes for quantities under the remaining uniform measure gives
\begin{equation}\label{eq:deletion}
 \beta\le\beta_0:=2\xi/\epsilon=.002a^3\le1/16384000,\qquad
 \rho_*-\bar d'\le\frac{\xi}{(1-\beta)^3}<2\xi.
\end{equation}

The second bound in \eqref{eq:deletion} follows from the potential and $2(1-\beta_0)^3>1$.

\paragraph{Why the labels survive.}
Conditioning $j$ independent samples to survive changes the
expectation of a function taking values in $[0,1]$ by at most
the probability of a deletion, $1-(1-\beta)^j\le j\beta$.
Thus the missing
codegrees of surviving pairs change by at most $\beta_0<.000005$. The frozen labels
satisfy both cutoffs in Section~\ref{sec:stability}. At termination each surviving
vertex satisfies $1-a-d'\le1-a-\rho_*+\epsilon<2a^2+\epsilon$.

We may now apply Lemma~\ref{lem:stability} in the restricted link.
We evaluate all quantities in \eqref{eq:stability}, including
those of \eqref{eq:triangles}, on the surviving vertices. The right side is
$\frac{1+h_*}{2}[\rho_*-\bar d'+(\rho-\rho_*)J']\le(1+h_0)\xi$.
It follows from \eqref{eq:stability}, \eqref{eq:parts} and \eqref{eq:wedge} that
\begin{equation}\label{eq:restricted}
\begin{gathered}
 D'\le17000\xi,\quad p'\le2500\xi,\quad
 m'\le5000\xi,\quad b'\le2500\xi,\\
 L'\le\frac{H(34000+2500)}{.83224}\xi<415\xi.
\end{gathered}
\end{equation}

Here $(1+h_0)/.00006<17000$ and $(1+h_0)/.00045<2500$.

\subsection{Restoring the original coordinates}

Different links may have lost different vertices. To compare
their partitions we return to the original vertex set and record
explicitly where a comparison is possible. Let $T_i(j)$ indicate that $j$ survives in $L(i)$. Write $C_{ij}(k,l)$ for sharing a
residual part at $j$ inside the restricted $L(i)$. Extend it by zero if any of $j,k,l$
was deleted there, or if either endpoint is outside the residual set. The centers $i,j$
are ordered. In particular $C_{ij}(k,l)=1$ implies $N_{ijk}N_{ijl}=1$. Define the
following errors on the original vertex set.
\begin{equation}\label{eq:errors}
\begin{aligned}
 D_{ij}(k,l)&=A_{ikl}N_{ijk}N_{ijl}(1-C_{ij}(k,l)),\\
 P_{ij}(k,l)&=M_4(i,j,k,l)N_{ijk}N_{ijl}(1-C_{ij}(k,l)),\\
 b_{ij}(k,l)&=I_4(i,j,k,l)C_{ij}(k,l).
\end{aligned}
\end{equation}

From here on, $D,p_{\mathrm{err}},b$ denote the respective expectations on four
independent original vertices, and $L=\mathbb{E} A_{ijk}A_{ijl}N_{ikl}$. In particular
$P_{ij}$ counts more than missing pairs across parts. It also
counts a missing edge when the two indicated triples were normal
but a deletion leaves no part to compare. Conditional on all
three inner vertices surviving, its mean is $m'$ for that outer link.
The corresponding means for the other errors are $D',b',L'$. Each restoration costs at
most $3\beta_0$, so \eqref{eq:restricted} gives
\begin{equation}\label{eq:restored}
 D,\ p_{\mathrm{err}},\ b,\ L\ \le 17000\xi+3\beta_0=.0060017a^3<.007a^3.
\end{equation}

Put $h_{ij}=\mathbb{E}_k A_{ijk}$ and $\mu_A=\mathbb{E}_{i,j} h_{ij}$.
In each restricted link, the signed mean estimate of
Lemma~\ref{lem:stability} gives $\mathbb{E}'h'\ge h_*-p'$.
Restoring two coordinates and using \eqref{eq:restricted} yields
\begin{equation}\label{eq:restored-mean}
 \mu_A\ge h_*-2500\xi-2\beta_0
 \ge a^2-.00400025a^3\ge.99a^2 .
\end{equation}
If $v$ survives in $L(x)$, then $h_{xv}\le H+\beta_0$ by the
pointwise assertion of the same lemma. The deleted centers have
mass at most $\beta_0$, so for every $x$,
\[
 G_x:=\mathbb{E}_v h_{xv}\le H+2\beta_0\le .0094501220703125<.01.
\]

\subsection{Ordering and the six-vertex count}\label{subsec:ordering}

We want two exceptional triples sharing a pair, with enough freedom
to test their other vertices in a second link. We normalize by the
mass of possible choices for one of those vertices. The ordering
below keeps this normalization under control even when we integrate
out a vertex of the shared pair.

Sample $x,y,z,w,u,v$ independently. Define
\[
 B_{xyz}=A_{xyz}\mathbf{1}_{\{h_{xz}\le h_{xy}\}}\mathbf{1}_{\{h_{xy}\le.01\}},
 \qquad W=\frac{B_{xyz}B_{xyw}}{h_{xy}},
\]
with zero contribution for a zero denominator. Symmetry in $y,z$ gives mass at least
$\mu_A/2$ before the cutoff, including ties. If $y$ survives in $L(x)$, then
$h_{xy}\le H+\beta_0<.01$. Hence $\mathbb{E} B_{xyz}\ge\mu_A/2-\beta_0$. With the other
coordinates fixed we have
\begin{equation}\label{eq:marginals}
 \mathbb{E}_y W\le1,\qquad
 \mathbb{E}_z W\le B_{xyw}\le1,\qquad
 \mathbb{E}_w W\le B_{xyz}\le1.
\end{equation}

When integrating over $y$, use the ordering to bound $W$ by
$A_{xyz}/h_{xz}$ and then use the symmetry of the triple.
When integrating over $z$ or $w$, retain the other factor $B$
and use the defining mean $h_{xy}$. If
the relevant mean vanishes, the corresponding exceptional indicator has zero mass.

\paragraph{The six vertices.}
We require an edge on $x,y,u,v$ and put $z,w$ in the same part
at the ordered centers $u,v$. Consider the weighted count
\[
 \Psi=\mathbb{E} W I_4(x,y,u,v)N_{uxy}N_{uxv} C_{uv}(z,w).
\]

Fix $x,y,u,v$. Let $m_i$ be the original $B_{xyz}$-weighted mass of $z$ in residual
part $i$ at $v$ in $L(u)$, all zero if $v$ was deleted. The parts cover precisely the
surviving $z$ with $N_{uvz}=1$ when $v$ survives. Thus
\[
\begin{aligned}
 \mathbb{E}_{z,w} B_{xyz}B_{xyw}C_{uv}(z,w)
 &=\sum_{i=1}^t m_i^2\\
 &\ge a\left(\sum_i m_i\right)^2\\
 &=a\left(\mathbb{E}_z B_{xyz}N_{uvz}T_u(v)T_u(z)\right)^2.
\end{aligned}
\]

\paragraph{Accounting for deletions.}
The original normality $N_{uvz}$ alone does not ensure survival. Set
\[
 X=I_4(x,y,u,v)N_{uxy}N_{uxv}\,
 \mathbb{E}_z B_{xyz}N_{uvz}T_u(v)T_u(z).
\]

The outside indicators square to themselves, and $X=0$ if $h_{xy}=0$. Cauchy--Schwarz
against $\sqrt{h_{xy}}$ gives
$\Psi\ge a\mathbb{E}(X^2/h_{xy})\ge(a/\mu_A)(\mathbb{E} X)^2$.
Fix $x,y,z$ with $B_{xyz}=1$. Then $\Pr_u(N_{uxy}=1)=1-h_{xy}\ge.99$.
For each such normal $u$, the frozen label gives
$\Pr_v(I_4(x,y,u,v)=1)\ge1-\theta$. Over the original independent
$u,v$, the probabilities of failing $N_{uxv}$ and $N_{uvz}$ are
$G_x$ and $G_z$, respectively, by symmetry. A union bound therefore
leaves probability at least $.99(1-\theta)-.02$ before the survival tests.

We must \emph{average before charging deletions}. Average over
$x,y,z$ with weight $B_{xyz}$, then drop the other indicators
to bound the two failures of survival by
$\mathbb{E}(1-T_u(v))+\mathbb{E}(1-T_u(z))\le2\beta_0$. These losses
are inside the square in the bound for $\Psi$, with no $1/h_{xy}$ factor.
By \eqref{eq:restored-mean}, $\beta_0/\mu_A\le .002 A_0/.99=1/15840$.
Consequently
\[
\begin{aligned}
 \mathbb{E}X&\ge[.99(1-\theta)-.02](\mu_A/2-\beta_0)-2\beta_0\\
 &\ge .4158157378125\,\mu_A>.41\mu_A.
\end{aligned}
\]
It follows that
\begin{equation}\label{eq:psi-lower}
 \Psi\ge\frac{a}{\mu_A}(\mathbb{E} X)^2\ge .41^2a\mu_A
 \ge .166419a^3.
\end{equation}

\subsection{Upper bound by incompatible implications}

We now follow the consequences of putting $z,w$ in the same part.
Barring errors, this forces $y,v$ into the same part at the
ordered centers $x,u$, contradicting the edge in the count.

For each error in the tables below, retain only its indicated
factors and $W$. Integrate the first listed variable by
\eqref{eq:marginals}, using the ordering for $y$ and the defining
mean for $z,w$. The other unused coordinates integrate freely,
reducing each weighted error to its four-variable expectation.

\paragraph{Closing the first wedge.}
The condition $W>0$ supplies $A_{xyz},A_{xyw}$ and $h_{xy},h_{xz},h_{xw}\le.01$. To bound the
part with $N_{xzw}=1$, drop the $u,v$ factors, integrate $u,v$ freely and take a fresh
independent $s$. Given $x,y,z,w$ as here, the probability of
\[
 I_4(x,s,z,w)N_{xsy}N_{xsz}N_{xsw}=1
\]
is at least $1-.139405-.03=.830595$ by the original threshold and the three mass
bounds. Unless one of $D_{xs}(y,z),D_{xs}(y,w)$ occurs, both same-part statements hold,
so transitivity gives $C_{xs}(z,w)$ and the test edge forces $b_{xs}(z,w)$.
Table~\ref{tab:initial} records the integrations for these three charges.

\begin{table}[htbp]
\centering
\caption{Charges for the initial weighted wedge.}\label{tab:initial}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lc@{}}
\toprule
Charge & Integrate by \eqref{eq:marginals} \\
\midrule
$D_{xs}(y,z)$ & $w$ \\
$D_{xs}(y,w)$ & $z$ \\
$b_{xs}(z,w)$ & $y$ \\
\bottomrule
\end{tabular}
\end{table}

It follows that $.830595\,\mathbb{E} WN_{xzw}\le2D+b$. Henceforth assume $A_{xzw}=1$.

\paragraph{Changing centers.}
We require two more triples to be normal, in the order of Table~\ref{tab:wedges}. Each failure
implies the displayed open wedge, a relabeling of $L$.

\begin{table}[htbp]
\centering
\caption{Normalities imposed in sequence and the cost of each failure.}\label{tab:wedges}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}clcc@{}}
\toprule
Requirement & Wedge on failure & Link and apex & Integration order \\
\midrule
$N_{uxz}$ & $A_{uxz}A_{xyz}N_{uxy}$ & $L(x)$, $z$ & $w,v$ \\
$N_{uzw}$ & $A_{uzw}A_{xzw}N_{uxz}$ & $L(z)$, $w$ & $y,v$ \\
\bottomrule
\end{tabular}
\end{table}

The last row uses both $A_{xzw}$ and the first requirement.
The two failures together cost at most $2L$.

\paragraph{The contradiction.}
We now have
$N_{uxy},N_{uxv},N_{uxz},N_{uzw},N_{uvz},N_{uvw}$,
the last two by $C_{uv}(z,w)$. Write $M_4(ijkl)$ for $M_4(i,j,k,l)$. Read
Table~\ref{tab:implications} in order. In each row either the charged error occurs or
the conclusion holds.

\begin{table}[!htbp]
\centering
\caption{Successive implications on the remaining support. The first center
specifies the outer link. The second specifies the partition within it.}\label{tab:implications}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rcllllc@{}}
\toprule
Row & Centers & Premises & Conclusion & Normalities or reason & Charge & \shortstack{Integration\\order} \\
\midrule
1 & $(u,v)$ & $C_{uv}(z,w)$ & $M_4(uvzw)$ & from $C$ & $b_{uv}(z,w)$ & $y,x$ \\
\addlinespace[3pt]
2 & $(z,u)$ & $A_{xzw}$ & $C_{zu}(x,w)$ & $N_{uxz},N_{uzw}$ & $D_{zu}(x,w)$ & $y,v$ \\
3 & $(z,u)$ & $M_4(uvzw)$ & $C_{zu}(v,w)$ & $N_{uvz},N_{uzw}$ & $P_{zu}(v,w)$ & $y,x$ \\
4 & $(z,u)$ & $C_{zu}(x,w),C_{zu}(v,w)$ & $C_{zu}(x,v)$ & transitivity & none & --- \\
5 & $(z,u)$ & $C_{zu}(x,v)$ & $M_4(uzxv)$ & from $C$ & $b_{zu}(x,v)$ & $w,y$ \\
\addlinespace[3pt]
6 & $(x,u)$ & $M_4(uzxv)$ & $C_{xu}(z,v)$ & $N_{uxz},N_{uxv}$ & $P_{xu}(z,v)$ & $w,y$ \\
7 & $(x,u)$ & $A_{xyz}$ & $C_{xu}(y,z)$ & $N_{uxy},N_{uxz}$ & $D_{xu}(y,z)$ & $w,v$ \\
8 & $(x,u)$ & $C_{xu}(y,z),C_{xu}(z,v)$ & $C_{xu}(y,v)$ & transitivity & none & --- \\
9 & $(x,u)$ & $C_{xu}(y,v)$ & $M_4(uxyv)$ & from $C$ & $b_{xu}(y,v)$ & $z,w$ \\
\bottomrule
\end{tabular}
\end{table}

The order of the centers is essential. The first row turns
agreement in a part into a missing quadruple. Each of the next
two groups of rows uses that kind of information in a new link.
In row 2, $D_{zu}(x,w)$ uses $A_{zxw}=A_{xzw}$,
so rows 2--5 work in $L(z)$ at $u$. In row 7, $D_{xu}(y,z)$ uses $A_{xyz}$, so rows
6--9 work in $L(x)$ at $u$. These equalities use the frozen labels. The indicators
$I_4,M_4,A,N$ are fully symmetric in their arguments. We never identify $C_{ij}$ with
$C_{ji}$.

Rows 3 and 6 use the enlarged $P$ of \eqref{eq:errors} even when a required vertex has
no part. Transitivity uses a single ordered pair of centers each time. The last
conclusion contradicts $I_4(x,y,u,v)=1$. Pointwise on the support of the integrand in
$\Psi$, at least one of $N_{xzw}$, the two wedge failures or the seven charged
indicators must hold. Multiplying this cover by $W$, integrating as listed and using
\eqref{eq:restored} gives
\begin{equation}\label{eq:psi-upper}
\begin{aligned}
 \Psi&\le\frac{2D+b}{.830595}+2L+3b+2D+2p_{\mathrm{err}}\\
 &<\left(\frac3{.83}+9\right).007a^3
 =\frac{7329}{83000}a^3<.089a^3.
\end{aligned}
\end{equation}

Together \eqref{eq:psi-lower} and \eqref{eq:psi-upper} give the contradiction
$.166419a^3\le\Psi<.089a^3$. By Section~\ref{sec:prelim} we obtain
\begin{equation}\label{eq:gap}
 \pi_r\le\pi_4\le\rho_*-10^{-10}t^{-3}\qquad(t\ge32,\ r\ge4).
\end{equation}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,draw=ink,line cap=round,
  every node/.style={font=\small,inner sep=2pt}]
  \node[anchor=west] at (0,4.48) {Density, $r\ge4$ and $q=t-1$ a prime power};
  \node[anchor=east] at (15.6,4.48) {$\pi_3=\rho_*=\dfrac{(t-1)^2}{t^2-t+2}$};
  \draw[-{Stealth[length=5pt]},ink!70] (.14,3.34) -- (15.52,3.34);
  \draw[line width=5pt,ink!22] (2.89,3.34) -- (9.95,3.34);
  \draw[thick] (2.89,3.34) -- (9.95,3.34);
  \draw[densely dashed] (9.95,3.34) -- (14.14,3.34);
  \foreach \x in {2.89,9.95,14.14} \draw[thick] (\x,3.21) -- (\x,3.47);
  \node at (2.89,3.81) {Ellis--Ivan--Leader};
  \node at (2.89,2.87) {$\prod_{i=1}^{r}(1-q^{-i})$};
  \node at (6.42,3.81) {$\pi_r$ lies here};
  \node at (9.95,3.81) {Upper bound};
  \node at (9.95,2.87) {$\rho_*-10^{-10}t^{-3}$};
  \node at (14.14,3.81) {$\rho_*$};
  \node at (12.28,3.01) {\emph{excluded}};
  \draw[ink!35] (.1,2.30) -- (15.5,2.30);
  \pgfmathsetmacro{\gapend}{13.74+1.25*ln(3*(32/31)^3)/ln(10)}
  \node[anchor=west] at (0,1.87) {Scaled gap $t^3(\rho_*-\pi_r)$};
  \node[anchor=east] at (15.6,1.87) {Logarithmic scale at $t=32$};
  \draw[ink!55] (.14,.91) -- (15.45,.91);
  \draw[ink!22,line width=5pt] (1.24,.91) -- (\gapend,.91);
  \draw[very thick] (1.24,.91) -- (\gapend,.91);
  \foreach \i in {-8,-6,-4,-2,0} {
    \draw ({1.24+1.25*(\i+10)},.79) -- ++(0,.24);
    \ifnum\i=0
      \node at (13.74,.42) {$1$};
    \else
      \node at ({1.24+1.25*(\i+10)},.42) {$10^{\i}$};
    \fi
  }
  \fill[ink] (1.24,.91) circle (2.8pt);
  \draw[fill=white,thick] (\gapend,.91) circle (2.8pt);
  \node at (1.24,.42) {$10^{-10}$};
  \node at (\gapend,1.34) {$3(t/q)^3$};
  \node at (7.82,1.34) {$10^{-10}\le t^3(\rho_*-\pi_r)<3(t/q)^3$};
\end{tikzpicture}
\caption{The gap for prime powers $q=t-1$ with $t\ge32$.
The top line shows the density bounds schematically. In the gap
estimate $10^{-10}t^{-3}\le\rho_*-\pi_r<3q^{-3}$, our density
bound gives the left endpoint and the basis construction gives
the right. After scaling by $t^3$, both endpoints are independent
of $r\ge4$.}
\label{fig:gap}
\end{figure}

\subsection{Sharpness of the exponent}

The upper bound on density gives one end of the interval in
Figure~\ref{fig:gap}. For the other end we use the basis
construction of Ellis, Ivan and Leader \cite[proof of Theorem~5]{EIL},
adjoining the zero vector as an isolated vertex to simplify the ordered-density
calculation. For a prime power $q=t-1$, take all vectors of $\mathbb{F}_q^4$ as
vertices and all linearly independent quadruples as edges. A dependent pair has empty
link. For an independent pair the quotient by its span has dimension two. Color the
nonzero images by their one-dimensional subspaces, using $q+1=t$ colors. Zero images
give isolates. Two vectors with the same color cannot complete an edge, so each pair
link is $K_{t+1}$-free. Independent blow-ups preserve this property and yield the
ordered density as a lower bound for $\pi_4$.

After $j$ independent choices exactly $q^j$ vectors are forbidden. Writing $x=1/q$, the
ordered density and the comparison identity are
\[
\begin{gathered}
 P_4=\prod_{i=1}^4(1-x^i)=1-x-x^2+2x^5-x^8-x^9+x^{10},\\
 (1+x+2x^2)(1-x-x^2+3x^3)-1=x^4+6x^5.
\end{gathered}
\]

Thus $\rho_*=1/(1+x+2x^2)=1-x-x^2+3x^3-(x^4+6x^5)/(1+x+2x^2)$, so
$\rho_*-\pi_4\le\rho_*-P_4=3q^{-3}+O(q^{-4})$ as $q$ tends to infinity through prime
powers.

More generally take independent $r$-tuples in $\mathbb{F}_q^r$. The same argument for
an independent $(r-2)$-set uses a two-dimensional quotient, and a dependent center has
empty link. For $0<x\le1/2$, bounding the product from $i=3$ onward by one minus the
sum of the omitted fractions (by induction) gives
\[
 \pi_r\ge\prod_{i=1}^r(1-x^i)
 \ge(1-x)(1-x^2)\left(1-\frac{x^3}{1-x}\right)
 =1-x-x^2+x^5.
\]

Combining the product estimate with \eqref{eq:gap} and the formula for
$\rho_*$ gives
\begin{equation}\label{eq:sharp}
 10^{-10}t^{-3}\le\rho_*-\pi_r<3q^{-3}
 \quad(q=t-1\text{ a prime power},\ t\ge32,\ r\ge4).
\end{equation}

By \eqref{eq:sharp}, $\rho_*-\pi_r=\Theta(t^{-3})$ uniformly in $r\ge4$ as $q=t-1$ tends to infinity
through prime powers. This completes the proof of Theorem~\ref{thm:separation}. Whether
$q^3(\rho_*-\pi_r)$ converges to a leading constant remains open.

\section{Equality and stability}\label{sec:converse}

To pass from approximate partitions to exact incidence, we choose
representatives whose exceptional neighborhoods nearly partition
the vertices. The symmetry of a missing triple
makes the line through two representatives independent of the
choice of center. For positive codegree we obtain the
necessary partition estimates by pairing links on a common set of
completions. Three more samples let us estimate the number of edits needed to
extend the construction to the whole vertex set.

Fix $t\ge3$, $q=t-1$ and $s=q^2+q+1$. Only the ordinary
density argument requires $t\ge32$.

\subsection{Extracting a plane}

The two arguments in Figure~\ref{fig:extraction} meet at the
following criterion. A plane exists if a sequence with the
exceptional pairs and greedy partitions of Section~\ref{subsec:shared}
satisfies
\begin{equation*}
 D+L+p+\mathbb E|h_x-h_*|=o(1).
 \tag{E}\label{eq:extract-plane}
\end{equation*}
Here $h_*=1/s$, $au_*=q/s$, and $D,L$ denote the disagreement and
open wedge probabilities of Section~\ref{sec:stability}, namely
\[
 D=\Pr(A_{yz}N_{xy}N_{xz}=1,\ \neg C_x(y,z)),\qquad
 L=\mathbb E A_{yz}A_{yw}N_{zw}.
\]
For $N_{xy}=1$ let $Q_x(y)$ be the part containing $y$ at $x$.
We need two facts about a typical normal pair. Its exceptional
neighborhoods should be nearly disjoint, and almost all of the
second neighborhood should lie in a single part at the first
center. Both follow from the identities
\[
 \mathbb E_{x,y} N_{xy}\mu(H_x\cap H_y)=L,\qquad
 \mathbb E_{x,y} N_{xy}\mu(H_y\setminus Q_x(y))=L+D,
\]
where the second integrand is zero on exceptional pairs.
The first identity follows by relabeling the apex of the open
wedge. For the second, when $N_{xy}=1$ we have the disjoint union
\[
 H_y\setminus Q_x(y)=(H_y\cap H_x)\mathbin{\dot\cup}
 \{z\in H_y\cap U_x:\neg C_x(y,z)\}.
\]
The two terms contribute $L$ and $D$, respectively. In particular,
$x\notin H_y$ and $y\in Q_x(y)$, so neither diagonal case contributes.

\paragraph{Choosing the points.}
Sample $s$ independent uniform vertices. With probability $1-o(1)$
the following conditions hold with a common tolerance tending to zero.
\begin{itemize}
\item Each sampled vertex $x$ has $h_x=1/s+o(1)$ and each of
its parts has mass $q/s+o(1)$.
\item For every sampled ordered normal pair $(x,y)$, both
$\mu(H_x\cap H_y)$ and $\mu(H_y\setminus Q_x(y))$ are $o(1)$.
\item For every ordered triple of distinct sample indices with all
three pairs normal, $M(x,y,z)=\mathbf1_{C_x(y,z)}$.
\end{itemize}
These assertions follow from Markov's
inequality, the two identities, and $b+m+v=o(1)$ by \eqref{eq:greedy}.
Indeed $|s_i^x-au_*|\le\sqrt{v_x}+a|h_x-h_*|$ for each part.
If $\varepsilon$ is the left side of \eqref{eq:extract-plane},
take tolerance $2\varepsilon^{1/4}$, requiring exact equality
when $\varepsilon=0$.
A fixed ordered triple violates its condition with probability
at most $b+m$, and the number of conditions is fixed.

We still need all pairs of representatives to be normal.
Here a probability bounded away from zero suffices. Expose the
vertices successively, requiring the one-vertex conditions at each step.
Given $j<s$ previous successes, the union of their exceptional sets
has mass at most $j/s+o(1)$, uniformly over these histories. The new
one-vertex conditions cost another $o(1)$. Thus the probability of
success through all $s$ steps is at least $s!/s^s-o(1)$, positive in
the limit. Imposing the remaining conditions costs $o(1)$
unconditionally. All points obtained are distinct since the diagonal
is exceptional.

\paragraph{Reading off the lines.}
Fix such a sample. No part at a sampled $x$ can contain $q+1$
other sampled points. Their exceptional sets would have union of mass at least $(q+1)/s-o(1)$ by
subtracting the pairwise intersections. Yet the bounds on
$\mu(H_y\setminus Q_x(y))$ put all but $o(1)$ of this union
in a single part of mass $q/s+o(1)$. As $s-1=tq$, every part contains exactly $q$ other
points.

Define the line through $x,y$ to consist of $x$ and the
sampled points of $Q_x(y)$. For a third sampled point $z$, membership
is equivalent to $C_x(y,z)$ and hence, by the sampled triple condition,
to $M(x,y,z)=1$. Thus symmetry of $M$ shows that swapping $x,y$ preserves the
line, as does replacing $y$ by any other point of its part. These
operations show that each pair determines exactly one line. Each
point is on $q+1$ lines, each of size $q+1$. From a point outside a
line, joining its $q+1$ points exhausts all lines through the outside
point. Thus distinct lines meet in one point. A noncollinear triple
exists since $s>q+1$. Its three lines cover $3q$ points, leaving
$s-3q=(q-1)^2>0$ choices for a fourth point off those lines. This proves the plane claim.

\paragraph{Ordinary density.}
Assume $t\ge32$ and $\pi_3=\rho_*$. Cloning gives $d_x=\rho_*+o(1)$
uniformly on an extremal sequence. Since $1-a-\rho_*<2a^2$,
Lemma~\ref{lem:stability} applies for large $n$ with the threshold
$.139405$. Now \eqref{eq:stability} reads
\[
 .00006D+.00045p+.02k\mathbb E u\Delta^2
 \le \tfrac{1+h_*}{2}(\rho_*-\bar d)=o(1).
\]
Since $u_x>1-H$, Cauchy--Schwarz gives $\mathbb E|\Delta|=o(1)$.
Together with \eqref{eq:wedge} this proves \eqref{eq:extract-plane}. Equality for $\pi_{\mathrm{link}}(t)$
implies equality for $\pi_3$ by Theorem~\ref{thm:plane}.

\subsection{The deficit in Luo's pairing argument}

For each covered pair we have two graphs on its set of
completions, one from each endpoint. Their missing pairs need
not coincide. The pairing bound counts a missing pair in one
graph with full weight if it is missing in both, and with half
weight otherwise. Keeping the individual edge densities in this
bound will tell us how close the two graphs must be to the
Tur\'an bound.

Luo's more general weighted theorem for the $r-1$ graphs arising in
uniformity $r$ applies to any family of $K_{q+1}$-free graphs
\cite[Theorem~3]{Luo}. For two graphs we need the intermediate
estimate on p.~10 of \cite{Luo}, before the substitution
$p_i\le1-1/q$. We give a direct proof.

\begin{lemma}[Two-graph pairing bound]\label{lem:pairing}
Let $G_1,G_2$ be $K_{q+1}$-free graphs on a common weighted
probability space, $q\ge2$. For two independent samples $u,v$,
including the diagonal, write $I_i=\mathbf1_{\{uv\in E(G_i)\}}$
and $p_i=\mathbb E I_i$. Then
\[
 \ell_i:=\mathbb E\frac{1-I_i}{1+I_1+I_2}
 \ge\frac{2-p_i}{2q}\qquad(i=1,2).
\]
\end{lemma}

\begin{proof}
It suffices to treat a finite weighted vertex set. Indeed, on a
general space sample $m$ independent vertices and pull back both
graphs to the $m$ indices with uniform weights. Each remains
$K_{q+1}$-free. The expected pair averages converge to the original
ones as $m\to\infty$, since equal indices have probability $1/m$.

\smallskip
\noindent\emph{Optimizing the weights.}
By symmetry take $i=1$. Write $p=p_1$ and
$h=\Pr(I_1=I_2=0)$. Since $\ell_1=(1-p+h)/2$, we must show
\[
 (q-1)p-qh\le q-2.
\]
Suppose otherwise. With both graphs fixed, maximize the left side
over the compact simplex of probability weights and restrict to
the positive support. Let $d_v$ be the neighbor mass of $v$ in
$G_1$ and $h_v$ its common nonneighbor mass in both graphs,
including $v$ itself. Transferring weight between two support
vertices gives derivative zero. The partial derivatives are
$2((q-1)d_v-qh_v)$, so averaging their common value gives
\[
 (q-1)d_v-qh_v=(q-1)p-qh>q-2
 \quad\text{for every support vertex }v.
\]
\smallskip
\noindent\emph{Exchanging a clique vertex.}
Since $p>(q-2)/(q-1)$, weighted Tur\'an gives a $q$-clique
in $G_1$. Among all $(q-1)$-cliques choose $J$ maximizing
$\sum_{v\in J}h_v$ (a single vertex if $q=2$). Its common neighborhood $W$ in
$G_1$ satisfies
\[
 \mu(W)\ge\sum_{v\in J}d_v-(q-2)>
 \frac q{q-1}\sum_{v\in J}h_v
\]
by the union bound. Two adjacent vertices of $W$ would extend
$J$ to a $K_{q+1}$, so $W$ is independent in $G_1$. Weighted
Tur\'an in $G_2[W]$ now gives $\int_W h_u\,d\mu(u)\ge\mu(W)^2/q$.
Some $u\in W$ has $h_u\ge\mu(W)/q$ strictly above the mean of
$h_v$ on $J$. Replacing a minimizing vertex of $J$ by $u$
contradicts the choice of $J$.
\end{proof}

\paragraph{The two deficits.}
Start with a nonempty $D_{3,t+1}$-free $3$-graph $\mathcal H$.
Delete isolates and let $n$ denote the remaining order. Take
$0<c\le\delta^+_2/n$. Declare the diagonal and all uncovered
pairs exceptional. For each $x$ write $U=U_x$, $G=L(x)[U]$ and,
for $y\in U$, put
\[
 W_y=N_G(y),\qquad r_y=\mu(W_y)\ge c,\qquad
 \tau_y=P r_y^2-\frac{2e(G[W_y])}{n^2},\qquad P=1-1/q.
\]
Here $W_y$ consists of all completions of $xy$. A $K_{q+1}$ in
$G[W_y]$ would extend by $y$ to a $K_{q+2}$ in $G$, so $\tau_y\ge0$.
All subset integrals below use the ambient probability measure
without renormalization. Suppressing $x$ in the integrands, set
\[
 R_x=\int_U r_y,\qquad S_x=\int_U r_y(r_y-c),\qquad
 T_x=\int_U\tau_y.
\]
Thus $S_x$ measures the excess of the codegrees over the
chosen minimum, weighted by the codegrees themselves, while
$T_x$ measures the shortfall from Tur\'an's bound in the
neighborhoods. The same deficit controls both. We claim that
\begin{equation*}
 \mathbb E_x S_x+\frac{c_*}{q}\mathbb E_x T_x
 \le(c_*-c)\mathbb E_x R_x.
 \tag{F}\label{eq:pair-deficit}
\end{equation*}

For each unordered covered pair $F=\{x,y\}$ let $d(F)$ be its
number of completions. Restrict $L(x),L(y)$ to this common
completion set with uniform probability measure. Use the notation
of Lemma~\ref{lem:pairing} and put
$\ell(F)=\mathbb E[1/(1+I_1+I_2)]$. Then
$\ell_1+\ell_2=3\ell(F)-1$, whence
\[
 \ell(F)\ge\frac13+\frac{4-p_1-p_2}{6q}
 =\frac1{3c_*}+\frac{(P-p_1)+(P-p_2)}{6q},
 \qquad \frac13+\frac{2+2/q}{6q}=\frac1{3c_*}.
\]

\paragraph{Summing over pairs.}
The denominator in the pairing weight has a counting interpretation.
It is the number of ways a given edge and vertex can arise from
the choice of the covered pair. In this setting the count in
Luo's Lemma~1 \cite{Luo} gives the exact identity, summing over
unordered covered pairs,
\[
 \sum_F d(F)^2\ell(F)
 =ne(\mathcal H)-\#\{X\in\tbinom V4:e(\mathcal H[X])=1\}
 \le ne(\mathcal H).
\]
Indeed, associate each ordered pair of completions $u,v$ of $F$
with $(e,w)=(F\cup\{u\},v)$. For fixed $(e,w)$ let $k(e,w)$ count
the pairs $F\subset e$ completed by $w$. When $w\in e$, only
$F=e\setminus\{w\}$ occurs and the diagonal $u=v$ contributes one.
Otherwise $k(e,w)=1+I_1+I_2$ for each eligible $F$, so the total
contribution is one whenever $k(e,w)>0$. The omitted pairs $(e,w)$
correspond bijectively to four-sets spanning exactly one edge.

Multiplication by $d(F)^2$ turns $P-p_1$ into $n^2\tau_y$ at $x$
and $P-p_2$ into the counterpart at $y$. Summing counts every
ordered covered pair once, giving
\[
 ne(\mathcal H)\ge\frac1{3c_*}\sum_F d(F)^2+
                  \frac{n^4}{6q}\mathbb E_x T_x.
\]
Since $r_y=d(F)/n$ at $x$ and $\sum_F d(F)=3e(\mathcal H)$,
\[
 n^4\mathbb E_x R_x=6ne(\mathcal H),\qquad
 n^4\mathbb E_x(S_x+cR_x)=2\sum_F d(F)^2.
\]
Substitution and multiplication by $6c_*/n^4$ prove
\eqref{eq:pair-deficit}. In particular $c\le c_*$ since $R_x>0$.
This finite upper bound also holds before deleting isolates.

\subsection{From restricted neighborhoods to the whole link}

A complete multipartite graph has a useful local feature.
Any two nonadjacent vertices have identical neighborhoods. We
measure the failure of this property in the residual link by
counting neighbors of one vertex that fail to be neighbors of the
other. Assume now $c>1/2$. With $G,U$ as above, set
\[
 B_x=\int_{\substack{y,z\in U\\yz\notin E(G)}}
          \mu(W_y\setminus W_z)\,d\mu(y)\,d\mu(z).
\]
For such a pair, including $y=z$, split $W_y$ into $A=W_y\cap W_z$
and $B=W_y\setminus W_z$. Bounding the internal edges of $A,B$
separately by Tur\'an and expanding $\tau_y$ gives
\[
 \frac{e_G(A,B)}{n^2}\ge P\mu(A)\mu(B)-\frac{\tau_y}{2},
 \qquad \mu(A)\ge r_y+r_z-u_x\ge2c-1.
\]
Each crossing edge has a unique orientation $wv$ with $w\in A$,
$v\in B$. If $y=z$ then $B$ is empty. Integrating the left side
over these ordered nonedges and counting first at $w$ gives
precisely the mass of configurations
\[
 y,z,v\in W_w,\qquad yz,zv\notin E(G),\quad yv\in E(G).
\]
These conditions force three distinct vertices spanning exactly
one edge. Such a triple cannot occur in a complete multipartite
graph. In the greedy $q$-partition of $G[W_w]$, either one of
the two missing pairs crosses parts or all three vertices share
a part, making $yv$ internal.
With $m_w',b_w'$ denoting the ordered errors for this partition,
the triple mass at fixed $w$ is at most $2m_w'+b_w'\le5\tau_w$
by \eqref{eq:greedy}, dropping the unused vertex in each charge.
Integrating over $w$ gives at most $5T_x$.
The integrated cost of the lower-bound error is
$\tfrac12\int_U\tau_y(u_x-r_y)\le T_x/2$. Thus
\begin{equation*}
 (1-1/q)(2c-1)B_x\le\tfrac{11}{2}T_x.
 \tag{T}\label{eq:transfer}
\end{equation*}

\paragraph{Recovering the residual mass.}
We can now relate this neighborhood comparison to the size
of the whole residual link. For fixed $y$, subtract the common
neighbors, first over all $z$ and then correcting for $z\in W_y$.
This gives
\[
 \int_{U\setminus W_y}\mu(W_y\setminus W_z)\,d\mu(z)
 =r_y(u_x-r_y)-\int_{W_y}r_v\,d\mu(v)+\frac{2e(G[W_y])}{n^2}.
\]
The double integral over $y\in U$ and $v\in W_y$ equals $\int_U r_v^2$.
Adding $T_x$ and writing $\kappa=1+1/q=1/(1-a)$ yields
\begin{equation*}
 \begin{aligned}
 B_x+T_x&=u_xR_x-\kappa\int_U r_y^2,\\
 (u_x-\kappa c)R_x&=B_x+T_x+\kappa S_x.
 \end{aligned}
 \tag{I}\label{eq:link-identities}
\end{equation*}
Every $U_x$ is nonempty, so $u_x\ge c$ and $R_x\ge cu_x\ge c^2$.
By nonnegativity in \eqref{eq:link-identities} and Tur\'an in $G$,
\[
 u_x\ge\kappa c,\qquad
 0\le p_x=(1-a)u_x^2-R_x\le(1-a)u_x(u_x-\kappa c).
\]

\paragraph{Disagreements and wedges.}
Use the greedy $t$-partition of $G$ at each center. We have $D\le m$
because exceptional pairs have no completion. For a wedge
$A_{yz}A_{yw}N_{zw}=1$, the vertices $y,z,w$ are distinct.
The mass of $x$ completing $zw$ and belonging to $U_y$ is at
least $c+u_y-1\ge2c-1$. Such an $x$ differs from all three vertices
and has $y,z,w\in U_x$. In its link $yz,yw$ are missing and $zw$
is present. Again either a missing pair crosses or the edge is
internal. Integration gives
\[
 (2c-1)L\le2m+b.
\]

\begin{proof}[Proof of Theorem~\ref{thm:plane-converse}]
The constructions in Section~\ref{subsec:examples} give sufficiency
by the finite upper bound above and Theorem~\ref{thm:plane}.
We have already proved necessity for ordinary density. Suppose now
$\gamma^+_2(D_{3,t+1})=c_*$. Take a sequence approaching this value
and delete isolates. The normalized minimum $c$ still tends to $c_*$
by the finite upper bound. Since $c_*=1/(1+1/q+1/q^2)\ge4/7$,
$2c-1$ stays bounded away from zero for all sufficiently large orders.
By \eqref{eq:pair-deficit} and \eqref{eq:transfer} the means of
$S_x,T_x,B_x$ tend to zero. Hence \eqref{eq:link-identities} gives
\[
 0\le\mathbb E(u_x-\kappa c)
 \le c^{-2}\mathbb E(B_x+T_x+\kappa S_x)=o(1).
\]
As $\kappa c_*=u_*$ this implies $\mathbb E|h_x-h_*|=o(1)$ and
$p=o(1)$. Now \eqref{eq:greedy} and the bounds on $D,L$ give
\eqref{eq:extract-plane}, proving necessity. At $q=6$, Bruck--Ryser
\cite{BR} excludes a plane since $6\equiv2\pmod4$ and $6$ is not a
sum of two squares. Thus Luo's bound is strict at this order.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:finite}]
There are no isolates, since deleting one would raise the normalized
minimum above the finite upper bound $c_*$. Take $c=c_*$. Even at
$q=2$ we have $2c_*-1=1/7$, $\kappa=3/2$ and $u_*=6/7$.
By \eqref{eq:pair-deficit}, $S_x=T_x=0$ at every vertex.
Equations \eqref{eq:transfer} and \eqref{eq:link-identities} force
$B_x=0$ and $u_x=\kappa c_*=u_*$. Therefore $p_x=0$ and
\eqref{eq:greedy} gives $b_x=m_x=v_x=0$ at every center.
The disagreement and wedge bounds yield $D=L=0$.

\smallskip
\noindent\emph{Identifying the classes.}
The exceptional relation is reflexive and symmetric. Any failure of
transitivity would contribute positive mass to $L$, so the sets
$H_x$ are precisely its equivalence classes. There are $s$ classes
of size $n/s$. At any center $x$, each other class lies in a single
part by $D=0$. Every part has mass $au_*=q/s$ and thus contains
exactly $q$ classes. Choose one representative per class. Since
$b_x=m_x=0$, the missing triples of representatives are exactly
the collinear triples of the plane given by the preceding incidence
argument, including the fourth point since $(q-1)^2\ge1$.

\smallskip
\noindent\emph{Recovering every triple.}
No edge uses a class twice. For three distinct classes, hold two
vertices fixed and use one of them as center. Replacing the third
vertex within its class preserves its part, hence also the edge
indicator. This proves the balanced independent blow-up description.
Every positive pair has exactly $q^2n/s$ completions, so the
normalized minimum is $c_*$ and $s\mid n$.
\end{proof}

\subsection{Stability in edit distance}

\begin{proof}[Proof of Corollary~\ref{cor:edit}]
We first obtain \eqref{eq:extract-plane} after deleting $o(n)$
vertices. The two hypotheses call for different deletions. For positive codegree, let $k_n$ be the number of
isolates. Since $\delta^+_2/(n-k_n)\le c_*$,
\[
 0\le k_n/n\le1-\frac{\delta^+_2/n}{c_*}=o(1).
\]
After deletion the normalized minimum still tends to $c_*$, so
the positive codegree proof applies.

For ordinary density, $\rho=\rho_*$ by Theorem~\ref{thm:plane}
and the assumed plane. The ordered density is the ordinary density
times $(1-1/n)(1-2/n)$, so the initial potential
$\Phi_n=\rho_*n^3-6e(\mathcal H_n)$ is $o(n^3)$.
By \eqref{eq:weighted} the potential stays nonnegative on every
induced subgraph. Use the deletion rule of \eqref{eq:potential}
with $\epsilon=10^{-7}$, removing vertices of current ordered
degree below $\rho_*-\epsilon$. While $m\ge n/2$ vertices remain,
each deletion costs at least $\epsilon n^2/2$ for large $n$.
Thus at most $2\Phi_n/(\epsilon n^2)=o(n)$ deletions can occur
and the process cannot reach $n/2$. On the remaining vertices,
\[
 0\le\rho_*-\bar d'=\Phi_m/m^3\le8\Phi_n/n^3=o(1),\qquad
 1-a-d'_x\le1-a-\rho_*+\epsilon<2a^2+\epsilon.
\]
The graph remains daisy-free. Apply the fresh threshold $.139405$
to the remaining missing codegrees. It lies between $.1394$ and
$.13941$ and makes the diagonal exceptional. Lemma~\ref{lem:stability}
now gives \eqref{eq:extract-plane} as in the ordinary density argument,
using $u_x>1-H$, Cauchy--Schwarz and \eqref{eq:wedge}.

\smallskip
\noindent\emph{Choosing representatives.}
In either case take $s+3$ independent uniform samples on the remaining
vertex set. We can fix the first $s$ as representatives
$x_1,\ldots,x_s$ as in the plane extraction, so that the following
conditions hold with conditional probability $1-o(1)$ over the last
three samples.
\begin{itemize}
\item No triple of distinct indices forms an open wedge or a
disagreement counted by $D$, in any ordering.
\item For every ordered triple of distinct indices with entries
$x,y,z$ and $y,z\in U_x$, we have
$M(x,y,z)=\mathbf1_{C_x(y,z)}$, even if $yz$ is exceptional.
\end{itemize}
Indeed, let $Z$ be the conditional failure probability given the first
$s$ samples. Before fixing them a union bound gives
$\mathbb E Z=O_s(L+D+b+m)=o(1)$ by \eqref{eq:extract-plane} and
\eqref{eq:greedy}. By Markov, $Z=o(1)$ outside a set of tuples of
probability $o(1)$. This leaves successful extractions, whose
probability is at least $s!/s^s-o(1)$ for fixed $t$.

\smallskip
\noindent\emph{Balancing the classes.}
Each $H_{x_i}$ has mass $1/s+o(1)$ and each pairwise intersection
has mass $o(1)$. Thus overlaps and uncovered vertices together
account for $o(n)$ vertices. Resolve the overlaps, assign the
uncovered vertices and restore all deleted vertices, keeping
$x_i$ in class $i$. Each provisional class has size $n/s+o(n)$.
Choose target sizes $\lfloor n/s\rfloor,\lceil n/s\rceil$ summing
to $n$. Moving $o(n)$ vertices from excess classes to deficient
ones gives an equitable partition $V_1,\ldots,V_s$. All triples
incident to restored or reassigned vertices together number $o(n^3)$.

\smallskip
\noindent\emph{Triples meeting several classes.}
Except with probability $o(1)$, the last three samples $u,v,w$
each belong to the exceptional set of their own representative
and satisfy both sample conditions. Collisions with one another
or the representatives cost $O_s(1/n)$. On this enlarged sample
exceptionality is an equivalence relation by absence of open
wedges. Its classes agree with the labels, since the representatives
are pairwise normal.

If the labels $i,j,k$ of $u,v,w$ are distinct, then
\[
 M(u,v,w)=M(x_i,v,w)=M(x_i,x_j,w)=M(x_i,x_j,x_k).
\]
To verify these equalities in order, use centers $v,w,x_i$,
respectively. At each center the vertex
being replaced and its representative are normal to the center
and exceptional to one another. Absence of disagreements puts
them in the same part. Their comparisons with the third vertex
therefore coincide, and the second sample condition gives the
equality. If exactly two labels agree, the corresponding vertices
share a part at the third center by the first condition. The second
condition applies even to this exceptional pair, forcing a missing
triple. This proves the prescribed rule on all but $o(n^3)$ triples
meeting several classes. For positive codegree, if all labels agree,
an exceptional pair has no completion. This gives the required
independent blow-up after $o(n^3)$ edits.

\smallskip
\noindent\emph{Recursion for ordinary density.}
In the restored partition put $n_i=|V_i|$, $\alpha_i=n_i/n=1/s+O(1/n)$
and $R_i=6e(\mathcal H_n[V_i])/n_i^3$. By \eqref{eq:weighted} and
Theorem~\ref{thm:plane}, $0\le R_i\le\rho_*$. The exact contribution
of internal triples to ordered density is $\sum_i\alpha_i^3R_i$.
Summing over ordered noncollinear triples of labels for the other
contribution gives
\[
 \begin{aligned}
 \frac{6e(\mathcal H_n)}{n^3}
 &=\sum_{(i,j,k)\ \mathrm{noncollinear}}\alpha_i\alpha_j\alpha_k
   +\sum_i\alpha_i^3R_i+o(1)\\
 &=\frac{(s-1)q^2}{s^2}+\frac1{s^3}\sum_iR_i+o(1).
 \end{aligned}
\]
The left side tends to $\rho_*=(s-1)q^2/s^2+\rho_*/s^2$.
Hence $\sum_i(\rho_*-R_i)=o(1)$, so every $R_i=\rho_*+o(1)$
by nonnegativity of each deficit.

Thus every class is itself nearly extremal. Repeat on the
original induced graphs, which remain daisy-free
and whose orders tend to infinity, choosing a plane separately at
each node. For fixed depth $j$ there are only finitely many nodes,
so the total error through these levels is $o_j(n^3)$. Complete
the recursion arbitrarily below them using the assumed plane.
By equitable splitting each depth-$j$ class has size at most
$\lceil n/s^j\rceil$. The remaining edits are confined to at most
\[
 s^j\binom{\lceil n/s^j\rceil}{3}
 =\frac{n^3}{6s^{2j}}+O_j(n^2)
\]
triples. For every $j$ the limsup of the minimum edit distance
divided by $n^3$ is at most $1/(6s^{2j})$. Letting $j$ tend to
infinity proves the assertion.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:linear}]
Corollary~\ref{cor:finite} handles $\varepsilon=0$, and for
$\varepsilon$ bounded away from zero the trivial bound $\binom n3$
suffices. Consider $0<\varepsilon\to0$. Since
$sn\varepsilon=q^2n-s\delta^+_2(\mathcal H)$ is a positive integer,
$1/n\le s\varepsilon$.

\smallskip
\noindent\emph{Controlling the errors.}
Deleting isolates costs at most $\varepsilon n/c_*$ vertices as in
Corollary~\ref{cor:edit}. In the remaining space let $c$ be the
normalized minimum positive codegree. We have
$c_*-\varepsilon\le c\le c_*$, so $2c-1$ stays bounded away from zero.
By \eqref{eq:pair-deficit}, \eqref{eq:transfer} and
\eqref{eq:link-identities},
\[
 \mathbb E(S_x+T_x+B_x)=O_t(\varepsilon),\qquad
 0\le\mathbb E(u_x-\kappa c)
 \le c^{-2}\mathbb E(B_x+T_x+\kappa S_x)=O_t(\varepsilon).
\]
Since $\kappa c_*=u_*$, we have $\mathbb E|h_x-h_*|=O_t(\varepsilon)$.
Applying \eqref{eq:greedy} and the bounds on $p_x,D,L$ following
\eqref{eq:link-identities} gives $p+b+m+D+L=O_t(\varepsilon)$.

\smallskip
\noindent\emph{Keeping the linear rate.}
The plane extraction need only succeed with probability bounded
away from zero. We can therefore control the total error by its
conditional mean on successful samples. For the $s$ random
representatives of Corollary~\ref{cor:edit}, let $Z$
be the conditional failure probability for the three additional samples.
Consider the nonnegative random variable
\[
 Z+\sum_{i=1}^s|h_{x_i}-1/s|
   +\sum_{i<j}N_{x_i x_j}\,\mu(H_{x_i}\cap H_{x_j}).
\]
Its expectation is $O_t(\varepsilon)$ by the union bound for $Z$ and
the intersection identity preceding the sampling argument in
Section~\ref{sec:converse}. Since the left side of
\eqref{eq:extract-plane} is $O_t(\varepsilon)$, successful plane
extraction has probability at least $s!/s^s-o_t(1)$ as
$\varepsilon\to0$, hence at least $\tfrac12 s!/s^s$ for $\varepsilon$
sufficiently small depending on $t$. Conditioning on this event
increases the mean by at most a factor $O_t(1)$. Choose a successful
tuple with the displayed quantity $O_t(\varepsilon)$. All its
$N_{x_i x_j}$ for $i<j$ equal one.

The sum of pairwise intersection masses bounds the excess from
overlap. Since the $s$ masses sum to $1+O_t(\varepsilon)$, the uncovered
mass is also $O_t(\varepsilon)$. Thus overlaps, uncovered vertices and
class-size errors cost $O_t(\varepsilon n)$ vertices in total.
Restoring isolates and rounding to equitable sizes preserve this bound
since $1/n\le s\varepsilon$. The representative replacements in
Corollary~\ref{cor:edit} now fail on a fraction at most
$Z+O_t(\varepsilon+1/n)=O_t(\varepsilon)$ of triples, including
collisions and triples affected by reassignments. This proves the
upper bound.

\smallskip
\noindent\emph{Sharpness.}
We delete a prescribed fraction of the edges so that every
covered pair loses the same number of completions. Take $n=sb$
with $b\ge2$. Label each class of a balanced
independent blow-up by $\mathbb Z/b\mathbb Z$ and delete every edge
whose three labels sum to zero. Each cross-class pair loses exactly one
completion in each of $q^2$ eligible classes, leaving $q^2(b-1)>0$.
The resulting $3$-graph is a $D_{3,t+1}$-free subgraph with no isolates
and $\varepsilon=c_*/b$. Exactly $1/b$ of the original edges were
deleted, since fixing the first two labels determines the third. Every
target has the same number of edges since $s\mid n$, and restoring the
deleted edges attains the edge-count lower bound. Hence
\[
 d_{\mathrm{edit}}=\frac{s(s-1)q^2 b^2}{6}
                  =\frac{s-1}{6s}\,\varepsilon n^3 .\qedhere
\]
\end{proof}

\section{Formal verification and finite checks}\label{sec:checks}

The companion repository contains the Lean proofs and a separate
arithmetic checker. The latter lets readers inspect individual
estimates and the finite case analysis behind the six-vertex count
independently of the formalization.

\newpage
\paragraph{Formal verification.}
An unconditional Lean~4 (v4.37.1, Mathlib) formalization of
Theorems~\ref{thm:plane}--\ref{thm:all},
Corollaries~\ref{cor:finite}--\ref{cor:linear},
Lemmas~\ref{lem:greedy} and~\ref{lem:stability},
Lemma~\ref{lem:pairing} (for arbitrary finite weighted probability
spaces, which suffices for all applications in this paper), the
Desarguesian and Ellis--Ivan--Leader constructions, and the
Bruck--Ryser obstruction (including orders~$6$ and~$33$) is available
in the \texttt{projective-planes-daisies} directory of the companion
repository
\href{https://github.com/Tchotchke/math-companions/tree/main/projective-planes-daisies}{\nolinkurl{github.com/Tchotchke/math-companions}}.
All formalized results are proved from first principles with zero
external hypotheses, pure-kernel verification (without
\texttt{native\_decide}), independent kernel replay via
\texttt{leanchecker}, and only Lean's standard axioms
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).

\paragraph{Independent arithmetic checks.}
A standalone Python~3.8+ verification script using only the standard
library is provided in the same repository directory.
It audits all divisions and uses exact rational arithmetic to check
the stability, pruning and restoration estimates and the bounds on
$\Psi$. It also checks the integration orders in
Tables~\ref{tab:initial}--\ref{tab:implications}.

For the final cover it tests $2^5\cdot15^2=7{,}200$ cases.
There are five free binary labels and, for each ordered pair of centers,
$15$ partitions of subsets of three slots. A separate enumeration
uses three named colors and an absent state per slot, giving
$2^5\cdot4^6=131{,}072$ raw assignments.
The survival test checks all four patterns of $T_u(v),T_u(z)$
for a normal endpoint of mass $1/1024$ at $t=32$.
The general inequality follows from the part masses in
Section~\ref{subsec:ordering}.

For Theorem~\ref{thm:plane-converse} the script checks the pairing
coefficient and the normalization in \eqref{eq:pair-deficit}.
It verifies the four-set identity on all $1{,}042$ labeled $3$-graphs
of orders three through five and tests \eqref{eq:pair-deficit}
on the eligible ones, as well as on a $21$-vertex Fano complement
blow-up before and after uncovering one pair.
It tests \eqref{eq:link-identities} on all $1{,}099$ labeled graphs
of orders one through five for $q=2,3,4$. For every $K_{q+2}$-free
graph among them, it counts ordered triples spanning one edge in
the $K_{q+1}$-free neighborhoods and checks the bound $5T_x$
and \eqref{eq:transfer}. It also checks the cyclic-deletion sharpness
examples of Corollary~\ref{cor:linear} for $q,b\in\{2,3,5\}$, checks
the arithmetic at orders six and $33$, constructs $\mathrm{PG}(2,q)$
for $q=2,3,5,7$ and verifies the crossovers and rounding in
Table~\ref{tab:bounds}.
These script-based checks are independent of the Lean~4 formalization
and directly verify the exact rational arithmetic and finite
enumerations.

\section{Proof of Theorem~\ref{thm:all}}\label{sec:all}

For intermediate values of the link parameter we return to the
four-vertex count, this time keeping the entire link at each center.
We choose partitions with as many crossing edges as possible and
measure how often two centers disagree about a triple. Comparing
the two counts gives a quadratic inequality for the density deficit.
Its positive root also lets us locate the first improvement over
Luo's bound.

\paragraph{The full links.}
Take an extremal sequence in uniformity three with $U_x=V$ and a maximum-crossing
partition at each center. Set $d=1-a-\rho\ge0$. At finite order $p_x=1-a-d_x=d+o(1)$
uniformly by cloning. Fix a subsequence on which all the bounded scalar averages used
below converge. In limiting displays the unsubscripted $b,m,v$ and other scalar
averages denote these subsequential limits. At finite order $b_x\le d+o(1)$ and
$m_x\le2d+o(1)$ uniformly.

We may assume $d\le2/t^2$, since a larger deficit already gives
both conclusions. Indeed the positive root in $g=td$ below is less than $2/t$
since $X_t>t/2$ and $Y_t>0$, as verified below independently of $d$. The rational
deficit in \eqref{eq:rational} is also smaller than $2/t^2$. Thus $1-a-2d\ge1-a-4a^2>0$
for $t\ge3$.

\paragraph{A lower bound from the common neighborhood.}
For the event $E_*$ from Section~\ref{subsec:neighborhood}, use
\eqref{eq:neighborhood} with unit weights and all eligible neighbors. The mean
total eligible mass over $x,w$ is exactly $\bar d-b$, since only internal edges of
$L(x)$ have been excluded from the edge count. Jensen and the preceding sign check give
\begin{equation}\label{eq:event-lower}
 \Pr(E_*)\ge\frac{(1-a-d-b)^2}{(t-1)^2}
 \ge\frac{(1-a-2d)^2}{(t-1)^2}.
\end{equation}

\paragraph{Disagreements between centers.}
For the upper bound we first estimate how often the part at
one center predicts a missing triple while the part at another
predicts an edge. Put
\[
 r_{yz}=\Pr_x(C_x(y,z),\neg C_y(x,z)),\qquad k_y=\mathbb{E}_z r_{yz}.
\]

Apply weighted Tur\'an to $L(y)$ with weights $1-r_{yz}$. The missing mass satisfies
\[
 a(1-k_y)^2\le 1-d_y-2\mathbb{E}_z r_{yz}q_{yz}
       +\mathbb{E}_{z,w}r_{yz}r_{yw}M(y,z,w).
\]

The last term is at most $k_y^2$ by independence of the sampled $z,w$ and $M\le1$.
Rearranging gives the following bound uniformly in $y$ at finite order, with
$1-a-d_y=d+o(1)$.
\begin{equation}\label{eq:disagreement}
 2\mathbb{E}_z r_{yz}q_{yz}\le d+2ak_y+(1-a)k_y^2+o(1).
\end{equation}

Put $b'_y=\Pr_{x,z}((y,z)\in B^x)$. A disagreement counted by $r_{yz}$ is an internal
edge in $L(x)$ if $xyz$ is an edge and a missing cross-pair in $L(y)$ otherwise. Hence
$k_y\le b'_y+m_y$ and $\mathbb{E} b'_y=b$.
The advantage of a maximum-crossing partition is that moving
a single vertex cannot improve it. In $L(x)$ let $y$ belong to
part $j$ and have $d_i(y)$ neighbors in part $i$. Moving it to part $i$ would change the crossing
count by $d_j(y)-d_i(y)\le0$. Thus $d_j(y)$ is at most $a$ times its degree. Averaging
over $x$ yields $b'_y\le a d_y$. Squaring the preceding bound on $k_y$ and using
$m_y\le2d+o(1)$ gives
\begin{equation}\label{eq:second-moment}
 \mathbb{E} k_y^2
 \le a(1-a-d)b+4db+4d^2
 \le a(1-a-d)d+8d^2.
\end{equation}

\paragraph{An upper bound from the second link.}
We split $E_*$ according to the parts of $L(y)$, just as in
Table~\ref{tab:normal}.

\begin{itemize}
\item If $\neg C_y(x,z)$, retain the disagreement and $M(w,y,z)=1$. Integrating over
$x,w$ given $y,z$ bounds the contribution by $\mathbb{E} r_{yz}q_{yz}$.
\item If $C_y(x,z)$ and $\neg C_y(w,z)$, then $(w,z)\in M^y$. Integrating out $x$ costs
at most $s_{yz}$, which can be averaged with $s_{yw}$ by symmetry of $M^y$ after
dropping the other conditions.
\item If $C_y(x,z)$ and $C_y(w,z)$, then $(x,w)\in B^y$ by transitivity and
$I(x,y,w)=1$. Integrating out $z$ costs at most the mass of that part.
\end{itemize}

For $\epsilon_i=s_i^y-a$, the vector $\epsilon$ has coordinate sum zero and squared
norm $v_y$. Projecting a unit coordinate vector and the average of two distinct
coordinate vectors onto the zero-sum subspace gives squared norms $1-a$ and $1/2-a$,
respectively, by subtracting $a$ in each coordinate. Cauchy--Schwarz therefore bounds
the last two charges together by
\[
\begin{gathered}
 a(m+b)+\mathbb{E}\big[(\sqrt{1/2-a}\,m_y+\sqrt{1-a}\,b_y)\sqrt{v_y}\big]
 \\
 \le a(m+b)+c d\sqrt v,\qquad
 c=\sqrt{1-a}+2\sqrt{1/2-a}.
\end{gathered}
\]

\paragraph{The quadratic inequality.}
The linear terms here and in \eqref{eq:disagreement} sum to at most
$2a(m+b)=2a(d+2b-v)\le6ad-2av$. Combining with \eqref{eq:second-moment},
\[
 \Pr(E_*)\le\frac d2+6ad+
 \frac{1-a}{2}\big[a(1-a-d)d+8d^2\big]-2av+cd\sqrt v.
\]

Since $3-4a>0$ and $(3-4a)^2-16(1-a)(1/2-a)=1$, we get
$c^2=3-5a+4\sqrt{(1-a)(1/2-a)}\le6-9a$.
Completing the square in $\sqrt v$ bounds the last two terms by $c^2d^2/(8a)$. Thus
\eqref{eq:event-lower} implies
\[
 \frac{(1-a-2d)^2}{(t-1)^2}
 \le\left(\frac12+6a+\frac{a(1-a)^2}{2}\right)d+
 \left((1-a)(4-a/2)+\frac{6-9a}{8a}\right)d^2.
\]

Substitute $d=ag$ and divide by $a^2$. The left side becomes $(1-2g/(t-1))^2$, so
$1\le X_tg+Y_tg^2$ with $X_t,Y_t$ as in the introduction.

Here $X_t>t/2$ and $Y_t>0$ since $(6t-9)/8\ge9/8>4/(t-1)^2$. The positive root gives,
by $\pi_r\le\pi_3$,
\begin{equation}\label{eq:root}
 \pi_r\le1-\frac1t-
 \frac{2}{t\big(X_t+\sqrt{X_t^2+4Y_t}\big)}.
\end{equation}

To get a simpler rational estimate, we test a value just below
the positive root. For $g_0=2/(t+17)$ the residual $(1-X_tg_0-Y_tg_0^2)/g_0^2$ is
\[
 R(t)=\frac t4+\frac{101}8+\frac{51}{4t}
       -\frac{19}{4t^2}-\frac{36}{t-1}+\frac4{(t-1)^2}.
\]

We have $R(3)=7/72$. For $s=t-4\ge0$,
\[
 8t^2(t-1)^2 R(t)=5714+10474s+6139s^2+1486s^3+137s^4+2s^5>0.
\]

Hence $g_0$ lies below the root, proving
\begin{equation}\label{eq:rational}
 \pi_r<1-\frac1t-\frac{2}{t(t+17)}.
\end{equation}

\paragraph{Where the bounds improve.}
The improvement over
\cite[Theorem~1.3]{HHLZZ} is $(23t-17)/(12t^2(t+17))>0$.
To compare \eqref{eq:root} with $U(r,q)$ put
$g_r=t(1-1/t-U(r,q))$. For $r=3,4$ respectively,
$g_r=q/d_r$ with $d_3=q^2+q+1$ and $d_4=q^2+1$.
Since $X_t,Y_t>0$, the quadratic bound is smaller than $U(r,q)$
precisely when
\[
 8t^2(d_r^2-X_tqd_r-Y_tq^2)>0.
\]
For $r=3$ this polynomial has positive coefficients in $t-16$.
Direct substitution gives negative values at every integer
$3\le t\le15$ for $r=3$ and $3\le t\le17$ for $r=4$.
Since $U(r,q)=(1-1/q)/(1-q^{-r})$ decreases with $r$, the
latter comparison excludes improvement for all $r\ge4$ through $t=17$.

For $t\ge18$ the definitions give $X_t<t/2+7$ and $Y_t<3t/4+3$.
Indeed $4/(t-1)<1/2$ and the product in $Y_t$ is less than four.
Writing $z=t-18$ gives
\[
 q^2-X_tq-Y_t>(t-1)(t/2-8)-3t/4-3
 =\tfrac12+\tfrac{35}4z+\tfrac12 z^2>0.
\]
Hence the positive root in $g=td$ of $X_tg+Y_tg^2=1$ exceeds $1/q$.
The right side of \eqref{eq:root} is therefore strictly below
$1-1/t-1/(tq)=1-1/q<U(r,q)$ for every $r\ge4$.
This proves Theorem~\ref{thm:all}.

The rational bound \eqref{eq:rational} improves on $U(3,q)$ precisely
when $q^2-16q+2>0$, first at $t=17$. Section~\ref{sec:checks}
describes the exact checks for these comparisons and Table~\ref{tab:bounds}.

\begin{table}[htbp]
\centering
\caption{Density bounds from Theorem~\ref{thm:all} and Luo's argument
\cite{Luo}, rounded upward to seven places. The last column gives
the reported flag-algebra bounds \cite[Tables~1--2]{BCL}.}\label{tab:bounds}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$t$ & \eqref{eq:root} & \eqref{eq:rational} & $U(3,q)$ & $U(4,q)$ & $\pi_3$ via \cite{BCL} \\
\midrule
3  & $0.6333018$ & $0.6333334$ & $0.5714286$ & $0.5333334$ & $0.50409$ \\
4  & $0.7251152$ & $0.7261905$ & $0.6923077$ & $0.6750000$ & $0.64475$ \\
\midrule
15 & $0.9289282$ & $0.9291667$ & $0.9289100$ & $0.9285957$ & --- \\
16 & $0.9335035$ & $0.9337122$ & $0.9336100$ & $0.9333518$ & --- \\
17 & $0.9375327$ & $0.9377163$ & $0.9377290$ & $0.9375144$ & --- \\
18 & $0.9411076$ & $0.9412699$ & $0.9413681$ & $0.9411878$ & --- \\
20 & $0.9471689$ & $0.9472973$ & $0.9475066$ & $0.9473757$ & --- \\
31 & $0.9663528$ & $0.9663979$ & $0.9667025$ & $0.9666679$ & --- \\
\bottomrule
\end{tabular}
\end{table}

\end{document}